\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,70,112}
\definecolor{teal}{RGB}{0,98,91}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Nonpolyhedrality of the quantum entropy cone},
 pdfauthor={Xuyang Peng},pdfkeywords={von Neumann entropy, quantum entropy cone, strong subadditivity, non-Shannon inequalities}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathcal Q}
\newcommand{\M}{\mathcal M}
\newcommand{\B}{\mathcal B}
\newcommand{\cO}{\mathcal O}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}[1]{\lVert#1\rVert_\infty}
\newcommand{\hs}[1]{\lVert#1\rVert_2}
\newcommand{\tn}[1]{\lVert#1\rVert_1}
\newcommand{\ie}{\iota}
\newcommand{\Ma}{Mat\'u\v{s}}
\newcommand{\given}{\mid}
\newcommand{\dd}{\Delta}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\TC}{TC}
\title{Nonpolyhedrality of the quantum entropy cone}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every \(m\ge20\), the closed cone of \(m\)-party von Neumann entropy vectors is nonpolyhedral. The closure of its image under three explicit balanced linear functionals has a non-exposed extreme ray.
We construct an irredundant infinite family of balanced inequalities on the same twenty parties. Identifying registers with the same label in these linear forms recovers the first \Ma{} family on four variables. The parameter counts vertices of an auxiliary path. A spectral induction bounds the probability of filtering independent inputs along the path, and a separate test controls the entropy cost of postselection.
For \(m\ge12\) we prove strict separation from the cone defined by strong subadditivity and weak monotonicity. The twelve-party inequality follows from a sharp matrix inequality comparing two states with a common marginal. Both constructions apply to arbitrary finite-dimensional states.
\end{abstract}

\section{Introduction}\label{sec:intro}

Can a finite list of linear inequalities characterize the marginal entropies of a quantum state, up to arbitrary approximation? We show that already for twenty parties every finite list is incomplete. We also give a single inequality on twelve parties that goes beyond the basic inequalities of quantum entropy.

For a state \(\rho\) on \(m\) finite-dimensional systems, write
\(S(J)=-\tr\rho_J\log_2\rho_J\) for the entropy of its marginal on \(J\subseteq[m]\), with \(S(\varnothing)=0\).
The closure of these vectors over all states and finite local dimensions is a convex cone \(\Q_m\) \cite{Pip}.
A linear form is \emph{balanced} if it vanishes on the space \(\M_m\) of modular functions \(J\mapsto\sum_{j\in J}u_j\). Its value is unchanged on adjoining independent local states to any parties.

\begin{theorem}[Nonpolyhedrality]\label{thm:main}
For \(m\ge20\) there is a linear map \(T\) with three balanced coordinates such that \(\overline{T(\Q_m)}\) is a full-dimensional cone in \(\mathbb R^3\) with a non-exposed extreme ray. In particular both \(\Q_m\) and \(\overline{q_m(\Q_m)}\) are nonpolyhedral, where \(q_m\) is the quotient by \(\M_m\).
\end{theorem}

The coordinates are given in \eqref{eq:projection}. Three is the smallest possible dimension for this conclusion, since every closed convex cone in the plane is polyhedral.

For set functions \(h\) with \(h(\varnothing)=0\), write \(h(J\mid K)=h(JK)-h(K)\), where juxtaposition denotes union. The \emph{basic cone} \(\B_m\) is given by
\begin{alignat*}{2}
 h(J\mid K)&\ge h(J\mid KL)&\qquad &\text{(strong subadditivity)},\\
 h(J\mid K)+h(J\mid L)&\ge0&&\text{(weak monotonicity)}
\end{alignat*}
for disjoint \(J,K,L\), allowing empty sets.
Strong subadditivity is due to Lieb and Ruskai \cite{LR} and gives weak monotonicity by purification. Pippenger proved \(\Q_m=\B_m\) for \(m\le3\) \cite{Pip}.

\begin{theorem}[Strict separation]\label{thm:cone}
For \(m\ge12\), \(\Q_m\subsetneq\B_m\). The twelve-party inequality \eqref{eq:twelve} holds throughout \(\Q_m\) and fails at a monotone point of \(\B_m\).
\end{theorem}

Linden and Winter \cite{LW} and Cadney, Linden and Winter \cite{CLW} derived further inequalities under exact entropy equalities. A sequence converging to a point of a face can stay off the face at every finite stage. An inequality valid on every input passes directly to the limit. Theorem~\ref{thm:cone} answers the existence question for an unconstrained inequality posed in \cite[Sec.~I]{CLW}. Theorem~\ref{thm:main} rules out a complete finite list at twenty parties.

\subsection{Two quantum constructions from four classical labels}

Zhang and Yeung \cite{ZY} separated the classical entropy cone from the cone of monotone submodular functions on four variables. \Ma{} \cite{Mat} proved nonpolyhedrality on the same four variables. Classical proofs can introduce auxiliary variables by joining distributions conditionally independently over their common marginal \cite{DFZ}. Even a joint extension can fail to exist for quantum states. For example, two qubits in a maximally entangled state factor from every other system.

We assign several registers to each of four labels. The registers may have different dimensions and arbitrary correlations. Replacing registers by labels in our linear forms recovers the classical inequalities. Conversely a classical distribution can be repeated deterministically across registers with the same label. This lets a curve of classical distributions on four bits reveal the geometry of the quantum cone.

\paragraph{Twenty parties.}
We recover the first family of \Ma{} inequalities using a path with one more vertex than the family index. Filters join independent inputs at neighboring vertices. An averaging argument reduces the cost of imperfect conditional independence to a single entropy deficit. To control it we follow a spectral subspace from one end of the path to the other. A separate test on four control registers per vertex bounds the normalization cost in every local estimate.

\paragraph{Twelve parties.}
For the first member of the family, the Zhang--Yeung inequality, we give a smaller construction. We replace a cancellation of conditional entropies by a geometric mean bound on a Hilbert--Schmidt norm. Moving registers across subsystem cuts gives the necessary eigenvalue bounds on overlapping marginals. Both proofs use Lemma~\ref{lem:mass} to locate a subspace of large probability in a state close to a tensor power.

\subsection{Balanced inequalities and the classical cone}

Cadney, Linden and Winter \cite{CLW} also asked whether all balanced classical inequalities hold for quantum states. Sun \cite{Sun} and Fanizza \cite{Fan} disproved this by conditioning the Zhang--Yeung inequality on a fifth quantum system. Fanizza obtained violations even on fully separable states. The ordinary four-party inequality remains open for quantum states.

Let \(\mathcal C_m\) be the closure of the entropy vectors of \(m\) finite-valued classical variables. For \(m\ge20\), combining these examples with Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:hierarchy}
 \overline{q_m(\mathcal C_m)}
 \ \subsetneq\ \overline{q_m(\Q_m)}
 \ \subsetneq\ q_m(\B_m).
\end{equation}
Classical distributions give diagonal states. Conditioning a classical inequality on a classical variable preserves validity by averaging. The balanced five-party violations thus give the first strict inclusion, with pure parties appended. The second follows from Theorem~\ref{thm:main}, since the image of a polyhedral cone is polyhedral and closed.

\subsection{Related work on computation, independence and geometry}\label{sec:related}

\paragraph{What a linear program can certify.}
In \emph{Quantum Entropy Prover}, Huang, Rippchen and Berta \cite{QEP} give a linear programming test for consequences of the basic inequalities and implement it in \texttt{qITIP}. The primal problem minimizes the proposed slack on \(\B_m\). The dual seeks a nonnegative linear combination of the defining inequalities. The test also admits homogeneous linear equality constraints. For each of our inequalities, the witness in Proposition~\ref{prop:irr} or Section~\ref{sec:result} makes the unconstrained primal unbounded below by positive scaling. For example, the witness in \eqref{eq:two-explicit} gives slack \(-1\). More generally, a finite system of linear constraints with finitely many auxiliary real variables defines a polyhedron after projection. Theorem~\ref{thm:main} rules out such an exact description of \(\Q_m\) for \(m\ge20\).

\paragraph{Which marginal independences can occur?}
Hern\'andez-Cuenca, Hubeny, Rangamani and Rota \cite{HHRR} asked which patterns of vanishing mutual informations between disjoint subsystems can occur, including subsystems containing the purifier. The nonnegativity of all these quantities defines the subadditivity cone. A pattern specifies the relative interior of one of its faces. For four parties they showed that the patterns allowed by the basic inequalities can already be realized by stabilizer states. Here one uses the characterization of the four-party stabilizer cone by the basic and Ingleton inequalities due to Linden, \Ma{}, Ruskai and Winter \cite{LMRW}.

He, Hubeny and Rota \cite{HHRlattice} studied the lattice of patterns obeying Klein's condition, which requires independence to persist on passing to smaller subsystems. Among the extreme rays of the six-party subadditivity cone satisfying strong subadditivity they found \(208\) genuinely six-party orbits \cite{HHRrays}. Hubeny and Rota \cite{HRhyper,HRforest} encoded these patterns by correlation hypergraphs. For vectors satisfying subadditivity and strong subadditivity in the purified description, chordality of the line graph of the correlation hypergraph characterizes realizability by a simple forest in the holographic graph model.

Section~\ref{sec:pattern} shows that one pattern alone gives our full three-coordinate image. We can require all mutual informations between disjoint nonempty subsystems to be positive, even with the purifier included.

\paragraph{Cones, realizations and linear maps.}
Christandl, Durhuus and Wolff \cite{CDW} proved nonhomogeneous bounds near the origin that imply that the set of exactly realizable entropy vectors is not a cone for \(m\ge3\). Our geometric question concerns the closure, where arbitrary positive rescaling is possible.

He, Hubeny and Rota \cite{HHRinner} obtained all extreme rays of the three-party quantum and four-party stabilizer entropy cones by grouping subsystems of higher-party states that saturate many subadditivity inequalities. There are two distinct set maps in the present proof. Grouping physical systems reads the entropy of an \emph{inverse image}. Repeating labels in a set function reads the value on an \emph{image}. The first operation is available on arbitrary states. The second transports classical distributions and separating set functions into the same space of coordinates. The estimate in Lemma~\ref{lem:repeat} relates the two maps.

\clearpage
\paragraph{Guide to the proofs.}
Section~\ref{sec:geom} explains the geometry. For the twenty-party proof in Sections~\ref{sec:ssa}--\ref{sec:finish}, see the two-vertex example in Section~\ref{sec:twovertices} and the projection schedules in Figures~\ref{fig:stages}--\ref{fig:swap}. The twelve-party proof starts in Section~\ref{sec:result} and uses the spectral estimates of Section~\ref{sec:typical}.

{\small\tableofcontents}

\section{Detecting nonpolyhedrality with three coordinates}\label{sec:geom}

For disjoint systems write
\[
 I_h(X:Y\mid Z)=h(X\mid Z)+h(Y\mid Z)-h(XY\mid Z).
\]
Omit the conditioning set if empty and the subscript when the entropy function is clear. For a set function \(f\) on four labels \(a,b,c,d\), put
\begin{align*}
 D(f)&=I_f(a:b)-I_f(a:b\mid d)-I_f(c:d),\\
 P(f)&=I_f(a:b\mid c),\quad Q(f)=I_f(a:c\mid b),\quad R(f)=I_f(b:c\mid a).
\end{align*}
For integers \(t\ge1\), the first \Ma{} family \cite{Mat}, in the notation of \cite{DFZ}, has slacks
\begin{equation}\label{eq:mat}
 M_t(f)=-tD(f)+\frac{t(t+3)}2P(f)+\frac{t(t+1)}2Q(f)+R(f).
\end{equation}
At \(t=1\) this is the Zhang--Yeung inequality \cite{ZY}. On \(P=Q=0\), the inequality reads \(tD\le R\). Letting \(t\) grow then gives \(D\le0\).

\subsection{Restriction by labels}

Let \(\pi\) assign the twenty parties to \(a,b,c,d\) with multiplicities \(4,6,6,4\), respectively. Write \(F_x=\pi^{-1}(x)\), \(F_J=\bigcup_{x\in J}F_x\) for a set of labels \(J\), and
\[
             (\ie f)(K)=f(\pi K)
\]
for a set of parties \(K\). We say that \(\Lambda\) restricts to \(M\) if \(\Lambda(\ie f)=M(f)\) for all set functions \(f\). The following theorem supplies the quantum input to the geometric argument.

\begin{theorem}[Twenty-party inequalities]\label{thm:lift}
For every integer \(s\ge2\) there is a balanced linear form \(\Lambda_s\) on the same twenty parties such that
\begin{equation}\label{eq:restriction}
 \Lambda_s(h)\ge0\quad (h\in\Q_{20}),\qquad \Lambda_s(\ie f)=M_{s-1}(f)
 \quad\text{for all }f .
\end{equation}
The form is given by Table~\ref{tab:rows} and \eqref{eq:lift}.
\end{theorem}

The assertion about restriction alone controls exact repetitions. To see nonpolyhedrality in three coordinates we need control near that subspace as well.

\subsection{A linear measure of the error in repeating labels}

Let \(\Omega\) be the set of twenty parties. For a set function \(h\) put
\begin{equation}\label{eq:tight}
 \widehat h(K)=h(K)-\sum_{j\in K} h(j\mid\Omega\setminus\{j\}).
\end{equation}
The map \(h\mapsto\widehat h\) vanishes on modular functions. For submodular \(h\), it retains submodularity and makes every increment nonnegative, since \(h(j\mid\Omega\setminus\{j\})\) is the smallest increment of \(j\). Define
\begin{equation}\label{eq:compress}
 f_h(J)=\widehat h(F_J),\qquad
 e(h)=\sum_x\sum_{j\in F_x}\big[\widehat h(F_x)-\widehat h(j)\big].
\end{equation}
Then \(f_h\) is submodular, since taking inverse images preserves unions and intersections.

\begin{lemma}\label{lem:repeat}
For every submodular \(h\) and every \(K\subseteq\Omega\),
\[
 0\le(\ie f_h)(K)-\widehat h(K)\le e(h).
\]
For \(h=\ie f\) we have \(\widehat h=h\), \(f_h=f\), and \(e(h)=0\).
\end{lemma}
\begin{proof}
Enlarge \(K\) to \(F_{\pi K}\) one fibre at a time. If \(j\in F_x\cap K\), adding the missing part of \(F_x\) increases \(\widehat h\) by at most \(\widehat h(F_x)-\widehat h(j)\), by diminishing returns. Every summand of \(e(h)\) is nonnegative. For \(h=\ie f\), deleting one party from \(\Omega\) leaves all labels present, so every subtracted term in \eqref{eq:tight} vanishes. The remaining identities follow directly.
\end{proof}

\subsection{The three coordinates and a classical curve}

Define the balanced linear map
\begin{equation}\label{eq:projection}
 \boxed{\displaystyle
 T(h)=(x,y,z)=
 \big(P(f_h)+Q(f_h)+e(h),\ D(f_h),\ R(f_h)\big).}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:lift}]
Let \(K=\overline{T(\Q_{20})}\). On \(\Q_{20}\), strong subadditivity gives \(P(f_h),Q(f_h)\ge0\), and \(e(h)\ge0\).
Let \(c_t\) be the sum of the absolute coefficients of \(\Lambda_{t+1}\) in the entropy coordinates. By balance and Lemma~\ref{lem:repeat},
\[
 M_t(f_h)=\Lambda_{t+1}(\ie f_h)
 \ge \Lambda_{t+1}(\widehat h)-c_t e(h)
 =\Lambda_{t+1}(h)-c_t e(h)\ge-c_t e(h).
\]
Thus on the entire closed image \(K\), for each fixed \(t\),
\begin{equation}\label{eq:support}
 x\ge0,\qquad t y\le z+\max\{c_t,t(t+3)/2\}\,x .
\end{equation}
Consequently \(x=0\) implies \(y\le0\). This order of the two steps is important. We pass to the closure for each fixed linear inequality, and only then let \(t\) tend to infinity on \(x=0\).

We exhibit a non-exposed extreme ray of \(K\). Recall that a ray is extreme if a sum of two cone elements lies on the ray only when both summands do. It is exposed if some supporting plane meets the cone in precisely that ray.

\paragraph{The face at \(x=0\).}
Every classical four-variable entropy vector \(f\) gives
\((P(f)+Q(f),D(f),R(f))\in K\) by deterministic repetition and Lemma~\ref{lem:repeat}. Write \(u_{ij}\) for the entropy function of a single uniform bit shared by labels \(i,j\) with the other two labels constant. The choices \(u_{bc}\) and \(u_{cd}\) give, respectively,
\[
         v=(0,0,1),\qquad w=(0,-1,0).
\]
The inequality \(z\ge0\) follows from submodularity of \(f_h\) and passes to the closure. Together with \(x=0\Rightarrow y\le0\) and convexity this gives
\begin{equation}\label{eq:face}
 K\cap\{x=0\}=\mathbb R_{\ge0}v+\mathbb R_{\ge0}w .
\end{equation}
In particular \(\mathbb R_{\ge0}v\) is extreme in \(K\). The choice \(u_{ac}\) gives \((1,0,0)\), so the cone is full dimensional.

\paragraph{Approach to the ray.}
Use the following distribution on four bits, with \(0<\varepsilon<1\) and \(p=(1-\varepsilon)/3\).
\[
 \begin{array}{c@{\qquad}cccc}
 \toprule
 abcd&0000&0011&0101&1010\\
 \midrule
 \text{probability}&\varepsilon&p&p&p\\
 \bottomrule
 \end{array}
\]
For each value of \(c\) and for each value of \(d\), at least one of \(a,b\) is fixed under that conditioning. Thus \(P=I(a:b\mid d)=0\). At \(\varepsilon=0\), \(Q=0\) since \(c\) is determined by \(b\), and \(I(a:b)=I(c:d)\) by inspection. Also \(R=2/3\), since \(b,c\) are complementary fair bits given \(a=0\) and are constant given \(a=1\).

As \(\varepsilon\downarrow0\), the entropy of a marginal changes by \(\varepsilon\log_2(1/\varepsilon)+O(\varepsilon)\) if the added atom has a new marginal value, and by \(O(\varepsilon)\) otherwise. This follows by expanding the positive masses at zero. Among \(a,b,c,d,ab,cd\) only \(cd\) gains a new value. In \(Q=f(ab)+f(bc)-f(b)-f(abc)\), both \(bc\) and \(abc\) gain a new value, and their logarithms cancel. We obtain
\begin{equation}\label{eq:tangent}
 x=O(\varepsilon),\qquad y=\varepsilon\log_2(1/\varepsilon)+O(\varepsilon),
 \qquad z\longrightarrow 2/3 .
\end{equation}

\paragraph{The supporting plane.}
Figure~\ref{fig:geometry} shows the approach in the section \(z=1\). A linear functional nonnegative on \(K\) and vanishing at \(v\) has the form \(\alpha x+\beta y\). Its value at \(w\) forces \(\beta\le0\). On the curve \eqref{eq:tangent}, \(y>0\) and \(x/y\to0\), forcing \(\beta\ge0\). Hence the only supporting plane through the ray is \(x=0\), which contains the entire face \eqref{eq:face}. This proves non-exposure, and therefore nonpolyhedrality, since every face of a polyhedral cone is exposed.

This argument is a three-coordinate version of the essential conditionality method of Kaced and Romashchenko \cite{KR}. Here \(x=0\) implies \(y\le0\), but no finite \(C\) makes \(y\le Cx\) valid on \(K\).

For \(m>20\) first restrict to twenty parties. The closure of the image stays the same by marginalization and the addition of pure parties. Since \(T\) is balanced it factors through \(q_m\), and the closure of the image of \(\overline{q_m(\Q_m)}\) under the induced map is again \(K\), by continuity. If either cone in the conclusion were polyhedral then its corresponding image would already be closed and polyhedral, a contradiction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=25cm,y=9cm,font=\small]
 \draw[black!50,->] (-0.014,0) -- (0.278,0) node[right,black]{\(x/z\)};
 \draw[black!50,->] (0,-0.106) -- (0,0.462) node[above,black]{\(y/z\)};
 \foreach \x in {0.1,0.2}{
   \draw[black!60] (\x,0.006) -- (\x,-0.006) node[below,black]{\(\x\)};
 }
 \foreach \y in {0.1,0.2,0.3,0.4}{
   \draw[black!60] (0.002,\y) -- (-0.002,\y) node[left,black]{\(\y\)};
 }
 \draw[ink,dashed,thick] (0,0) -- (0,0.445);
 \draw[ink,very thick,->] (0,0) -- (0,-0.104);
 \node[ink,anchor=west] at (0.007,-0.078) {\(x=0,\ y\le0\)};
 \fill[ink] (0,0) circle (2pt) node[below left]{\(v\)};
 \draw[teal,very thick] plot coordinates {
    (0.0000000,0.0000000) (0.0000234,0.0003241) (0.0000939,0.0011099) (0.0002115,0.0022532)
    (0.0003765,0.0037000) (0.0005894,0.0054138) (0.0008506,0.0073670) (0.0011607,0.0095380)
    (0.0015200,0.0119092) (0.0019294,0.0144655) (0.0023893,0.0171945) (0.0029007,0.0200850)
    (0.0034641,0.0231275) (0.0040805,0.0263134) (0.0047505,0.0296351) (0.0054752,0.0330858)
    (0.0062555,0.0366593) (0.0070922,0.0403499) (0.0079865,0.0441526) (0.0089392,0.0480626)
    (0.0099516,0.0520756) (0.0110246,0.0561876) (0.0121596,0.0603949) (0.0133575,0.0646939)
    (0.0146197,0.0690814) (0.0159474,0.0735545) (0.0173419,0.0781101) (0.0188046,0.0827458)
    (0.0203367,0.0874588) (0.0219397,0.0922469) (0.0236151,0.0971076) (0.0253643,0.1020389)
    (0.0271889,0.1070387) (0.0290904,0.1121049) (0.0310704,0.1172358) (0.0331307,0.1224293)
    (0.0352727,0.1276839) (0.0374984,0.1329977) (0.0398094,0.1383692) (0.0422076,0.1437967)
    (0.0446949,0.1492788) (0.0472731,0.1548138) (0.0499443,0.1604003) (0.0527104,0.1660369)
    (0.0555734,0.1717222) (0.0585356,0.1774548) (0.0615990,0.1832333) (0.0647659,0.1890563)
    (0.0680385,0.1949227) (0.0714191,0.2008310) (0.0749101,0.2067800) (0.0785140,0.2127683)
    (0.0822333,0.2187947) (0.0860704,0.2248579) (0.0900280,0.2309567) (0.0941089,0.2370898)
    (0.0983156,0.2432558) (0.1026512,0.2494535) (0.1071183,0.2556817) (0.1117200,0.2619391)
    (0.1164594,0.2682242) (0.1213394,0.2745359) (0.1263634,0.2808729) (0.1315345,0.2872337)
    (0.1368560,0.2936170) (0.1423315,0.3000215) (0.1479644,0.3064458) (0.1537583,0.3128884)
    (0.1597168,0.3193480) (0.1658438,0.3258230) (0.1721432,0.3323121) (0.1786189,0.3388136)
    (0.1852750,0.3453261) (0.1921157,0.3518480) (0.1991452,0.3583776) (0.2063680,0.3649134)
    (0.2137885,0.3714536) (0.2214115,0.3779966) (0.2292417,0.3845405) (0.2372839,0.3910837)
    (0.2455431,0.3976242)
 };
 \foreach \x/\y/\e in {0.016356/0.074905/0.01,0.100765/0.246776/0.05,0.245543/0.397624/0.10}{
   \fill[teal] (\x,\y) circle (1.8pt) node[below right]{\(\varepsilon=\e\)};
 }
\end{tikzpicture}
\caption{A section at \(z=1\). The four-atom distributions approach \(v\) tangentially to the vertical supporting line. On the line, only the downward half belongs to the section. The plotted arc joins the points \((x/z,y/z)\) from the marginal entropies at \(\varepsilon=0.1(j/80)^2\), \(0\le j\le80\).}\label{fig:geometry}
\end{figure}

\subsection{A witness for each individual inequality}

Nonpolyhedrality concerns all possible descriptions of a cone. For the particular family in Theorem~\ref{thm:lift} we can also show that deleting any one member weakens the list, even in the presence of all basic inequalities. We keep the assignment of parties fixed.

\begin{proposition}\label{prop:irr}
For each \(t\ge1\), a monotone submodular function satisfies all \(\Lambda_{j+1}\ge0\) with \(j\ne t\) and violates \(\Lambda_{t+1}\ge0\). In particular no member follows from the others and the basic inequalities.
\end{proposition}
\begin{proof}
Let \(v_*\) be the four-label function from \cite[Theorem~4]{ZY}, with singletons of value \(2\), pairs of value \(3\) except \(v_*(cd)=4\), and larger sets of value \(4\).
Its successive gains belong to \(\{2\},\{1,2\},\{0,1\},\{0\}\), so it is monotone submodular. Recall the shared-bit functions \(u_{xy}(J)=\mathbf1_{\{J\cap\{x,y\}\ne\varnothing\}}\). Direct substitution gives
\[
\begin{array}{c|cccc}
 &D&P&Q&R\\ \hline
 v_*&1&0&0&0\\
 u_{ac}&0&0&1&0\\
 u_{bc}&0&0&0&1
\end{array}
\]
and therefore, for \(f_t=(2t+1)v_*+2u_{ac}+(t^2-\tfrac12)u_{bc}\),
\[
 \Lambda_{j+1}(\ie f_t)=M_j(f_t)=(j-t)^2-\tfrac12 .
\]
The lift preserves monotonicity and submodularity since \(\pi\) preserves unions and \(\pi(J\cap K)\subseteq\pi J\cap\pi K\). These properties imply the basic inequalities.
\end{proof}

\subsection{Fixing the pattern of marginal independence}\label{sec:pattern}

Consider the map \(T\) of \eqref{eq:projection} on twenty-party states. Its image is unchanged if we restrict to states with no vanishing mutual information between disjoint nonempty subsystems, including those containing a purifying party.

Indeed let \(u(J)=1\) for all nonempty \(J\), with \(u(\varnothing)=0\). This is the vector of one uniform bit shared by all parties. Since it is a repetition of the common bit on four labels, Lemma~\ref{lem:repeat} gives \(e(u)=0\). On that bit \(P,Q,R\) vanish and \(D=1-0-1=0\), so \(T(u)=0\).
Tensor any input with this independent shared bit. Its entropy vector changes from \(h\) to \(h+u\), with \(T(h+u)=T(h)\).

To include the purifier, purify the bit by the state
\((|0\rangle^{\otimes21}+|1\rangle^{\otimes21})/\sqrt2\) and group its last qubit with the original purifier. Every nonempty proper subsystem of the added pure state has entropy one. Each mutual information under consideration therefore increases by one bit, or by two if the two sets cover the purified system. In particular the non-exposed ray and the approaching curve in Figure~\ref{fig:geometry} can both be witnessed within this single pattern.

\section{The cost of imperfect conditional independence}\label{sec:ssa}

We turn to Theorem~\ref{thm:lift}. Start with the entropy function \(f\) of four classical variables. Take \(s\) independent draws of the pair \(ad\) conditional on a single draw of \(bc\). Each four-variable marginal has the prescribed entropies, and the total entropy is \(f(bc)+s f(ad\mid bc)\). We first ask what remains of this calculation when the extensions may have different marginals and may be correlated given \(bc\).

Fix an integer \(s\ge2\). Consider any state on \(B,C\) and \(X_i=A_iD_i\), \(1\le i\le s\). Write \(g\) for its entropy function and \(g_i\) for the restriction to \(A_i,B,C,D_i\) in the roles \(a,b,c,d\). Define
\begin{equation}\label{eq:deficit}
 G=g(BCX_1\cdots X_s),\qquad
 \Delta=g(BC)+\sum_i g(X_i\mid BC)-G .
\end{equation}
Strong subadditivity gives \(\Delta\ge0\). For the classical construction just described, \(\Delta=0\) and \(g_i=f\) for every \(i\).

\begin{lemma}[Averaging over extensions]\label{lem:average}
For the state above,
\begin{equation}\label{eq:average}
 \frac1s\sum_{i=1}^s M_{s-1}(g_i)\ge -(2s-1)\Delta .
\end{equation}
\end{lemma}
\begin{proof}
Put \(p_i=P(g_i)\), \(q_i=Q(g_i)\) and \(J_i=I(A_i:B\mid D_i)+I(C:D_i)\). The chain rule gives \(R(g_i)=I(B:C)-I(A_i:B)+p_i\). Consequently
\begin{equation}\label{eq:conversion}
 \frac{M_{s-1}(g_i)}s
 =\frac{I(B:C)}s+\frac{s+1}2p_i+\frac{s-1}2q_i
 -I(A_i:B)+\frac{s-1}s J_i .
\end{equation}
We will account for the last coefficient by omitting the first vertex in an ordered sum.

Choose any ordering of the vertices and number them in that order. Set
\[
 Y_i=A_1\cdots A_{i-1},\qquad
 \delta_i=I(X_i:X_1\cdots X_{i-1}\mid BC).
\]
Then \(\sum_i\delta_i=\Delta\). For every \(j\),
\[
 I(A_j:B\mid CY_j)\le I(A_j:BY_j\mid C)
       =p_j+I(A_j:Y_j\mid BC)\le p_j+\delta_j .
\]
Interchanging \(B,C\) and summing by the chain rule gives the two bounds
\begin{align}
 I(Y_i:B\mid C)&\le\sum_{j<i}(p_j+\delta_j),&
 I(Y_i:C\mid B)&\le\sum_{j<i}(q_j+\delta_j).\label{eq:prefix}
\end{align}

For \(i\ge2\) we have
\begin{align*}
 I(A_i:B)&\le I(A_i:B\mid Y_i)+I(A_i:Y_i),\\
 I(A_i:Y_i)&\le I(Y_i:D_i)+I(A_i:Y_i\mid D_i),\\
 I(Y_i:D_i)&\le I(C:D_i)+I(Y_i:D_i\mid C),\\
 I(A_i:Y_i\mid D_i)&\le I(A_i:B\mid D_i)+I(A_i:Y_i\mid BD_i).
\end{align*}
Each step adjoins a system and expands by the chain rule, using strong subadditivity. By \eqref{eq:prefix} the two remainders obey
\begin{align*}
 I(Y_i:D_i\mid C)
 &\le I(Y_i:B\mid C)+I(Y_i:X_i\mid BC)
 \le\sum_{j<i}p_j+\Delta,\\
 I(A_i:Y_i\mid BD_i)
 &\le I(Y_i:X_i\mid B)
 \le I(Y_i:C\mid B)+I(Y_i:X_i\mid BC)
 \le\sum_{j<i}q_j+\Delta .
\end{align*}
Indeed \(I(Y_i:X_i\mid BC)\le\delta_i\), so each remainder uses at most \(\sum_{j\le i}\delta_j\) of the deficit.

At the first vertex \(Y_1\) is empty and no \(J_1\) is needed. Moreover
\[
 \sum_i I(A_i:B\mid Y_i)=I(A_1\cdots A_s:B)
 \le I(B:C)+\sum_i p_i+\Delta
\]
by adjoining \(C\) and applying the prefix bound to all \(s\) terms. Combining gives
\[
 \sum_i I(A_i:B)
 \le I(B:C)+\sum_i p_i+\sum_{i=2}^s J_i
      +\sum_{j<i}(p_j+q_j)+(2s-1)\Delta.
\]
Now average this inequality over all permutations of the fixed state. Each vertex is first with probability \(1/s\) and has \((s-1)/2\) successors on average. Use \eqref{eq:conversion} to conclude.
\end{proof}

In particular the classical conditional draws give \(M_{s-1}(f)\ge0\). For quantum inputs we will use a single state constructed by filtering. Its total entropy will be bounded from below. To use that bound, we arrange the rest of \eqref{eq:average} into conditional entropies with nonnegative weights.

\subsection{Ten conditional entropy bounds}

Set
\[
 \alpha=\frac{s+1}2,\quad \beta=\frac{s-1}2,\quad
 u=\frac1s,\quad z=1-u,\quad w=\frac{(s-1)(s-2)}s,\quad m_s=2s-1 .
\]
Define \(\Phi_s(f)=\sum_{(r,S,T,\lambda)}\lambda f(S\mid T)\) using Table~\ref{tab:rows}. We will assign a distinct quadruple of registers to each group \(r\). The grouping is chosen so that all estimates within a quadruple can use the same ordered product of projections.

\begin{table}[ht]
\centering
\caption{The terms of \(\Phi_s\). Each group uses four physical registers.}\label{tab:rows}
\begin{tabular}{cccc@{\qquad\qquad}cccc}
\toprule
 \(r\)&\(S\)&\(T\)&\(\lambda\)&\(r\)&\(S\)&\(T\)&\(\lambda\)\\
\midrule
 1 & \(a\)&\(b\)&\(\alpha-u\)& 3 & \(a\)&\(c\)&\(\beta\)\\
 1 & \(b\)&\(a\)&\(u\)&        3 & \(ac\)&\(\varnothing\)&\(1\)\\
 1 & \(ab\)&\(cd\)&\(z\)&     3 & \(d\)&\(abc\)&\(s\)\\
 2 & \(d\)&\(a\)&\(z\)&       4 & \(bd\)&\(\varnothing\)&\(z\)\\
 2 & \(ad\)&\(bc\)&\(w\)&     4 & \(c\)&\(abd\)&\(z\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:rows}
For any four-label set function \(f\),
\begin{equation}\label{eq:identity}
 \Phi_s(f)=m_s\big[f(abcd)-z f(bc)\big]+\frac1s M_{s-1}(f).
\end{equation}
For the \(2s+2\) systems in Lemma~\ref{lem:average},
\begin{equation}\label{eq:cover}
                 m_s G\le\sum_i\Phi_s(g_i).
\end{equation}
\end{lemma}

\begin{proof}
The four rows with \(ST=abcd\) contribute
\[
 m_s f(abcd)-z f(cd)-w f(bc)-s f(abc)-z f(abd).
\]
Adding the six remaining rows and subtracting \(m_s[f(abcd)-zf(bc)]\) gives
\[
 u I_f(b:c)+\alpha P(f)+\beta Q(f)-I_f(a:b)
      +z[I_f(a:b\mid d)+I_f(c:d)] .
\]
By \eqref{eq:conversion} this is \(M_{s-1}(f)/s\), an algebraic identity for every \(f\). To obtain \eqref{eq:cover}, sum \eqref{eq:identity} over \(g_i\), observe that
\[
 \sum_i[g_i(abcd)-zg_i(bc)]=G+\Delta ,
\]
and use Lemma~\ref{lem:average}. The two multiples of \(\Delta\) cancel.
\end{proof}

\section{The twenty-party linear forms}\label{sec:forms}

It remains to realize the bound of Lemma~\ref{lem:rows} using only entropies of a single twenty-party input. Here is the intended comparison. Each vertex starts with a fresh tensor power of that input. The \(a,d\) systems stay at their own vertices. Each of \(b,c\) is collected into one system extending along the whole path. We will construct one output state for which the total entropy \(G\) is large and every term of every \(\Phi_s(g_i)\) is small. We first give the resulting linear form.

\subsection{Reading the register indices}\label{sec:indices}

The input has sixteen data registers \(x_r\) and four controls, all distinct. A subscript \(r=1,\ldots,4\) denotes a group in Table~\ref{tab:rows}. A sign on a control denotes its port. In the array below, reading \emph{across} gives the four data registers \(D_x\) with one label. Reading \emph{down} a numbered column gives the quadruple used for one group of entropy estimates.
\[
\begin{array}{c@{\quad}cc@{\quad}cc@{\quad}cc}
\toprule
 &\multicolumn{2}{c}{r=1,2}&\multicolumn{2}{c}{r=3,4}
 &\multicolumn{2}{c}{\text{controls}}\\
 \cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
 \text{label}&1&2&3&4&-&+\\
 \midrule
 a&a_1&a_2&a_3&a_4&&\\
 b&b_1&b_2&b_3&b_4&b_-&b_+\\
 c&c_1&c_2&c_3&c_4&c_-&c_+\\
 d&d_1&d_2&d_3&d_4&&\\
 \bottomrule
\end{array}
\]
Write \(\Omega\) for the full input and \(D_x=x_1x_2x_3x_4\). For \(x=b,c\), let
\[
 D_x^-=x_1x_2,\quad D_x^+=x_3x_4,\qquad
 E_x^-=D_x^-x_-,\quad E_x^+=D_x^+x_+ .
\]
The left and right ports are \(U^-=E_b^-E_c^-\), \(U^+=E_b^+E_c^+\), with control parts \(V^-=b_-c_-\), \(V^+=b_+c_+\).
For an input entropy function \(h\), put
\[
 \mu=I_h(U^-:U^+),\qquad \mu_0=I_h(V^-:V^+),\qquad
 \gamma=(s-1)(\mu-\mu_0).
\]

Strong subadditivity, in the form of monotonicity of mutual information under discarding systems, gives \(\mu\ge\mu_0\). The quantity \(\gamma\) is the cost of normalizing the filtered output in a local entropy estimate. In particular this cost vanishes on repeated labels.

\subsection{The coefficients}

For \(x=a,d\) let \(b_x=h(D_x)\). For \(x=b,c\) let
\begin{align}
 b_x={}&s\,[h(D_x)-h(D_x^-)-h(D_x^+)]\notag\\
       &+h(E_x^-)+(s-1)h(E_x^+E_x^-)+h(E_x^+).
 \label{eq:bx}
\end{align}
The first line subtracts the mutual information of the two data halves once per vertex. The second counts the two ends and the \(s-1\) internal edges.
For a label set \(S\) write \(S_r=\{x_r:x\in S\}\). For a row in Table~\ref{tab:rows} put
\begin{equation}\label{eq:cost}
 c_r(S,T)=h(S_r\mid T_r)
 +\sum_{x\in S}\big[b_x-h(x_r)\big]
 +\big[1+(s-1)|S\cap\{b,c\}|\big]\gamma .
\end{equation}
The asserted form is
\begin{equation}\label{eq:lift}
 \boxed{\displaystyle
 \Lambda_s(h)=s\!\!\sum_{(r,S,T,\lambda)}\!\!\lambda\,c_r(S,T)
             -m_s\big[s h(\Omega)-(s-1)\mu\big].}
\end{equation}
The sum uses exactly the ten rows of Table~\ref{tab:rows}. Only the coefficients depend on \(s\). For \(s=2\), the expanded inequality is \eqref{eq:two-explicit}.

For example, the first row estimates \(a\) given \(b\) at a vertex. It costs \(h(a_1\mid b_1)+h(D_a)-h(a_1)+\gamma\). The second row estimates \(b\) given \(a\). It costs \(h(b_1\mid a_1)+b_b-h(b_1)+s\gamma\), since now the system being estimated extends to the two ends of the path.

\paragraph{Balance.}
On a modular input, \(\mu=\mu_0=0\) and \(b_x\) is the sum of the singleton values with label \(x\), multiplied by \(s\) for \(b,c\). Each \(c_r(S,T)\) then equals \(\sum_{x\in S} b_x\).
The total weight of the rows with \(x\in S\) is \(m_s\) for \(a,d\) and \(m_s/s\) for \(b,c\), also immediate from \eqref{eq:identity} on modular functions. Thus \(\Lambda_s\) vanishes.

\paragraph{Restriction.}
For \(h=\ie f\), \(\mu=\mu_0=f(bc)\), \(b_x=f(x)\) and \(c_r(S,T)=f(S\mid T)\). Equation~\eqref{eq:identity} gives \(\Lambda_s(\ie f)=M_{s-1}(f)\).
It remains to prove that \(\Lambda_s\) is nonnegative on arbitrary quantum inputs.

\paragraph{The goal of filtering.}
For the remaining proof fix a state \(\rho\) with entropy function \(h\) on \(\Omega\) and an integer \(s\). Write \(\omega=\rho^{\otimes n}\). We seek an output on \(B,C\) and \(A_v,D_v\), \(1\le v\le s\), with entropies \(g,g_v\) as in \eqref{eq:deficit}, satisfying
\begin{align}
 \liminf_{n\to\infty} n^{-1}G
   &\ge s h(\Omega)-(s-1)\mu,\label{eq:global}\\
 \limsup_{n\to\infty} n^{-1}g_v(S\mid T)
   &\le c_r(S,T) \qquad\text{for every row and every vertex }v.\label{eq:row}
\end{align}
The factor \(s\) in the first term of \eqref{eq:lift} counts the \(s\) uses of the table in \eqref{eq:cover}. All weights are nonnegative. Thus these estimates imply \(\Lambda_s(h)\ge0\).

\section{Spectral estimates for filtered tensor powers}\label{sec:typical}

We collect the estimates used in both constructions. All partial traces are unnormalized. An operator on a subsystem acts by the identity on unspecified factors. In \(\tr_X\) the subscript lists the systems traced out, and in \(\rho_X\) it lists those retained. The norms \(\|\cdot\|_\infty,\|\cdot\|_2,\|\cdot\|_1\) are the operator, Hilbert--Schmidt and trace norms.

A filter is a contraction \(K\) acting by \(u\mapsto KuK^\dagger\) before normalization. We group \(n\) copies of each register together, suppressing \(n\) on operators. For nonnegative sequences write
\[
 x_n\preceq r\quad\text{if }x_n\le 2^{nr+o(n)},\qquad
 x_n\succeq r\quad\text{if }x_n\ge 2^{nr-o(n)}.
\]
Rates add under multiplication of bounds in the same direction. The underlying states and the number and order of the filters stay fixed as \(n\) grows.

\subsection{Marginal projections}

Let \(\rho\) have entropy function \(h\), let \(\omega=\rho^{\otimes n}\), and put \(\epsilon_n=n^{-1/4}\). For each subsystem \(J\) used below let \(P_J\) be the spectral projection of \(\omega_J\) for the interval
\[
 [2^{-n(h(J)+\epsilon_n)},\,2^{-n(h(J)-\epsilon_n)}].
\]
Chebyshev's inequality for the sum of \(n\) independent negative log eigenvalues sampled according to the spectrum of \(\rho_J\) gives \(\tr(P_J\omega_J)=1-o(1)\). The sampled variable has finite variance. Directly from the interval,
\begin{equation}\label{eq:typ}
 \rank P_J\le 2^{n(h(J)+\epsilon_n)},\quad
 P_J\omega_JP_J\le 2^{-n(h(J)-\epsilon_n)}\one,\quad
 P_J\le 2^{n(h(J)+\epsilon_n)}\omega_J .
\end{equation}

Two different properties of these projections will be used. First, any fixed product of them disturbs the reference state by \(o(1)\) in trace norm, provided each projection has high probability on that state. Indeed, on a purification \(\psi\) and for projections \(C_j\),
\begin{equation}\label{eq:telescope}
 \|(C_k\cdots C_1-\one)\psi\|\le\sum_j\|(C_j-\one)\psi\|.
\end{equation}
To see \eqref{eq:telescope}, expand the difference with later contractions on the left. Each summand is the square root of the rejection probability on the original vector. The trace norm difference of the two rank-one operators is at most twice the vector norm difference, and partial trace preserves the bound.

Second, for disjoint \(X,Y\),
\begin{equation}\label{eq:part}
 \op{\tr_X(P_Y P_{XY}P_Y)}\preceq h(X\mid Y).
\end{equation}
Indeed use the last estimate in \eqref{eq:typ} on \(P_{XY}\), trace out \(X\), and use the middle estimate on \(Y\). Replacing \(P_{XY}\) by any smaller positive operator preserves the estimate. So does further compression by a contraction on \(X\) and a contraction on \(Y\) separately. For \(C\) acting on \(X\), \(\tr_X(CDC^\dagger)\le\tr_X D\) for \(D\ge0\) follows by testing against any positive operator on \(Y\). We will use this observation to keep track of the order of noncommuting filters.

\subsection{A lower bound on a subspace of large mass}

The probabilities of interest may be exponentially small. An additive trace norm error of \(o(1)\) is useful if we first use it to locate a spectral subspace.

\begin{lemma}[A spectral lower bound]\label{lem:mass}
Let \(\tau_Z\ge0\) satisfy \(\tn{\tau_Z-\omega_Z}=o(1)\). There is a projection \(G_Z\) with
\begin{equation}\label{eq:mass}
 \tau_Z\ge 2^{-n(h(Z)+2\epsilon_n)}G_Z,\qquad
 \tr(\omega_ZG_Z)=1-o(1).
\end{equation}
Every projection with the latter property has rank at least \(2^{nh(Z)-o(n)}\).
\end{lemma}
\begin{proof}
Take \(G_Z\) to be the spectral projection of \(\tau_Z\) for eigenvalues at least the stated threshold. The low part \(D=(\one-G_Z)\tau_Z\) satisfies both \(0\le D\le\tau_Z\) and \(D\le 2^{-n(h(Z)+2\epsilon_n)}\one\). Hence
\[
 \tr D\le \tr[(\one-P_Z)\tau_Z]+2^{-n(h(Z)+2\epsilon_n)}\rank P_Z=o(1).
\]
Use trace norm closeness to transfer the high mass back to \(\omega_Z\). For the rank bound use
\[
 1-o(1)=\tr(G_Z P_Z\omega_ZP_Z)
 \le 2^{-n(h(Z)-\epsilon_n)}\rank G_Z .
\]
\end{proof}

\subsection{Conditional entropy after postselection}\label{sec:filters}

The next estimate separates the effect of the last filter from the cost of normalizing the output. It will be applied to several factorizations of the same operator.

\begin{lemma}[Normalization cost]\label{lem:conditional}
On \(XY\), let \(u\ge0\), \(p=\tr(MuM^\dagger)>0\), and \(\nu=MuM^\dagger/p\). Then
\[
 S_\nu(X\mid Y)\le\log_2\op{\tr_X MM^\dagger}+\log_2(\tr u/p).
\]
\end{lemma}
\begin{proof}
Put \(D=MM^\dagger\), \(D_Y=\tr_X D\). By concavity of conditional entropy,
\[
 S_\nu(X\mid Y)\le \tr\nu_Y\log_2 D_Y-\tr\nu\log_2 D .
\]
Indeed concavity follows by conditioning a mixture on a classical index and applying strong subadditivity. Take the tangent at \(\sigma=D/\tr D\) toward \(\nu\). The derivative of joint entropy is \(-\tr(\nu-\sigma)\log_2\sigma\), and similarly on \(Y\). The normalization constants cancel. The calculation takes place on the respective supports, which contain those of \(\nu,\nu_Y\).
The first term is at most \(\log_2\op{D_Y}\). Jensen's inequality in an eigenbasis of \(D\) gives
\[
 -\tr\nu\log_2D\le\log_2\tr(\nu D^+)
 =\log_2\frac{\tr(uM^\dagger D^+M)}p\le\log_2\frac{\tr u}p,
\]
where \(D^+\) inverts \(D\) on its support and vanishes on the kernel. The last step uses that \(M^\dagger D^+M\) is an orthogonal projection.
\end{proof}

\begin{lemma}[Enlarging a subsystem]\label{lem:pass}
Let \(X=X_1X_2,\ Y=Y_1Y_2\). If \(W\) acts on \(X_1Y_1\) and \(K_X,K_Y\) are filters on \(X,Y\), then \(M=(K_X\otimes K_Y)W\) satisfies
\begin{equation}\label{eq:pass}
 \op{\tr_X MM^\dagger}
 \le\op{\tr_{X_2} K_X^\dagger K_X}
      \op{\tr_{X_1}WW^\dagger}.
\end{equation}
\end{lemma}
\begin{proof}
For \(C=\tr_{X_2}K_X^\dagger K_X\), cycling only factors on the traced system yields
\[
 \tr_X MM^\dagger=K_Y\big(\tr_{X_1}[(C\otimes\one_{Y_1})WW^\dagger]
                          \otimes\one_{Y_2}\big)K_Y^\dagger .
\]
The map of \(C\) inside parentheses is positive, since for \(C\ge0\) we can place \(C^{1/2}\) on both sides of \(WW^\dagger\). Use \(C\le\op{C}\one\) and contractivity of \(K_Y\).
\end{proof}

\section{A lower bound for tests along a path}\label{sec:prob}

The next proposition explains why a path of arbitrary fixed length can be handled with only two ports per vertex. It applies to any tests of high probability on the edge reference state. We apply it to products of projections in Section~\ref{sec:path}.

\begin{proposition}[Path probability]\label{prop:path}
Let \(\omega_{XY}=\rho_{XY}^{\otimes n}\) for a fixed bipartite state \(\rho\) with entropy function \(h\). For \(1\le v\le s\), let \(\tau_v\) be a subnormalized state on \(Y_vX_v\), copies of \(Y,X\), with
\[
 \tn{(\tau_v)_{X_v}-\omega_X}+\tn{(\tau_v)_{Y_v}-\omega_Y}=o(1).
\]
For \(1\le e<s\) let \(A_e\) be a contraction on \(X_eY_{e+1}\) with
\(\tr(A_e\omega_{XY}A_e^\dagger)=1-o(1)\), using the canonical relabelling. Then
\begin{equation}\label{eq:pathtest}
 p=\tr\Big[\Big(\bigotimes_{e=1}^{s-1} A_e^\dagger A_e\Big)
              \Big(\bigotimes_{v=1}^s\tau_v\Big)\Big]
 \ \succeq\ -(s-1)I_\rho(X:Y),
\end{equation}
with identities on the free ports \(Y_1,X_s\).
\end{proposition}

Only the individual port marginals of \(\tau_v\) are prescribed. This allows arbitrary correlation between the outcomes at adjacent edges. For a single edge the bound says that the exponential cost of passing a test for a correlated pair on a product input is at most the mutual information. To iterate, we need to carry a lower bound on the operator left over at the next port.

\subsection{Crossing an edge}

For a positive operator \(T_Z\) depending on \(n\), write
\[
 T_Z\ \unrhd_{\omega_Z}\ r
 \quad\Longleftrightarrow\quad
 T_Z\ge 2^{nr-o(n)}G_Z
 \ \text{for projections }G_Z\text{ with }\tr(\omega_ZG_Z)=1-o(1).
\]
By Lemma~\ref{lem:mass}, closeness to \(\omega_Z\) in trace norm gives this bound at rate \(-h(Z)\).

\begin{lemma}\label{lem:across}
Let \(A\) be an edge contraction as in Proposition~\ref{prop:path}. If \(T_X\unrhd_{\omega_X}r\), then
\[
 B_Y:=\tr_X[A^\dagger A(T_X\otimes\one_Y)]
          \ \unrhd_{\omega_Y}\ r+h(XY)-h(Y).
\]
\end{lemma}
\begin{proof}
The map from \(T_X\) to \(B_Y\) is positive, since the two square roots of \(T_X\) can be cycled to opposite sides of \(A^\dagger A\) inside the partial trace. It suffices to replace \(T_X\) by the projection \(G_X\) in the hypothesis. Denote the resulting operator by \(B'_Y\). We will show that the low spectrum of \(B'_Y\) has small mass for \(\omega_Y\).

Let \(L\) project onto the eigenvalues of \(B'_Y\) below
\[
 \lambda=2^{n(h(XY)-h(Y)-4\epsilon_n)}.
\]
For a purification \(\psi\) of \(\omega_{XY}\), insert the upper bound on \(P_{XY}\omega_{XY}P_{XY}\) from \eqref{eq:typ} to obtain
\begin{align*}
 \|A(G_X\otimes L P_Y)P_{XY}\psi\|^2
 &\le 2^{-n(h(XY)-\epsilon_n)}
   \tr\big[A^\dagger A(G_X\otimes L P_Y L)\big]\\
 &=2^{-n(h(XY)-\epsilon_n)}\tr\big[P_Y L B'_Y L P_Y\big]\\
 &\le 2^{-n(h(XY)-\epsilon_n)}\lambda\rank P_Y
 \le 2^{-2n\epsilon_n}.
\end{align*}
The order \(LP_Y\) puts the spectral projection immediately next to \(B'_Y\) and leaves the rank bound on the outside.

Replacing \(L\) by \(\one\) in the vector gives norm \(1-o(1)\), by \eqref{eq:telescope}, contractivity, and the success assumption on \(A\). The triangle inequality thus gives
\(\|A(G_X\otimes(\one-L)P_Y)P_{XY}\psi\|=1-o(1)\).
Dropping \(A,G_X\) for an upper bound, and using \(P_Y P_{XY}\psi=\psi+o(1)\) in vector norm, gives \(\tr[\omega_Y(\one-L)]=1-o(1)\). Now \(B'_Y\ge\lambda(\one-L)\), as desired.
\end{proof}

\subsection{Passing through a vertex}

\begin{lemma}\label{lem:through}
For a vertex state \(\tau_{YX}\) as in Proposition~\ref{prop:path}, if \(B_Y\unrhd_{\omega_Y}r'\), then
\[
 T'_X:=\tr_Y[(B_Y\otimes\one_X)\tau_{YX}]
 \ \unrhd_{\omega_X}\ r'-h(X).
\]
\end{lemma}
\begin{proof}
Use positivity of the map in \(B_Y\) to replace it by the lower bound \(2^{nr'-o(n)}G_Y\). The operator \(U_X=\tr_Y[(G_Y\otimes\one_X)\tau_{YX}]\) is positive and at most \(\tau_X\), and
\[
 \tn{\tau_X-U_X}=\tr[(\one-G_Y)\tau_Y]=o(1)
\]
by the hypothesis on \(\tau_Y\). Hence \(U_X\) is \(o(1)\) from \(\omega_X\) in trace norm by the hypothesis on \(\tau_X\). Apply Lemma~\ref{lem:mass}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:path}]
Begin with \(T_{X_1}=(\tau_1)_{X_1}\), at rate \(-h(X)\). In \eqref{eq:pathtest} trace out \(X_1\) to produce \(B_{Y_2}\) as in Lemma~\ref{lem:across}. Tracing \(Y_2\) against \(\tau_2\) gives \(T_{X_2}\) as in Lemma~\ref{lem:through}. All remaining edge effects act outside the systems just traced out. The net change in the lower rate is
\[
 h(XY)-h(Y)-h(X)=-I_\rho(X:Y).
\]
After \(s-1\) steps, \(T_{X_s}\unrhd_{\omega_X}-h(X)-(s-1)I_\rho(X:Y)\). Its trace is \(p\). The rank estimate of Lemma~\ref{lem:mass} restores the factor \(2^{nh(X)-o(n)}\).
\end{proof}

\section{The path test}\label{sec:path}

We now build the state in \eqref{eq:global}--\eqref{eq:row}. Return to the twenty-party notation of Section~\ref{sec:forms}.

Take \(s\) independent vertices, each with input \(\omega\), and append a vertex index \(v\) to the registers at that vertex. Edge \(e\), \(1\le e<s\), joins \(U^+_e\) to \(U^-_{e+1}\).
Figure~\ref{fig:path} illustrates the grouping. Each port is used at most once. There are two unpaired ends, indexed by \(0,s\).
For \(x=b,c\) the output systems along this path are
\begin{equation}\label{eq:edges}
 Z_{x,0}=E^-_{x,1},\qquad
 Z_{x,e}=E^+_{x,e} E^-_{x,e+1}\ (1\le e<s),\qquad
 Z_{x,s}=E^+_{x,s}.
\end{equation}
Set \(B=\prod_{e=0}^s Z_{b,e}\), \(C=\prod_{e=0}^s Z_{c,e}\),
\(A_v=D_{a,v}\), \(D_v=D_{d,v}\), using products for concatenation. These partition the output.

Every projection on an internal edge is defined using the original joint marginal on the indicated plus and minus registers \emph{within one copy of the input}, relabelled onto the two vertices. Its reference state can therefore be correlated even though the input to the path test is a product over vertices.

\begin{figure}[ht]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \i/\x in {1/0,2/4.5,3/9}{
   \filldraw[draw=ink!65,fill=ink!4,rounded corners=2pt] (\x-1.95,0) rectangle (\x+1.95,1.75);
   \node[text=ink] at (\x,1.4) {vertex \(\i\)};
   \node at (\x,0.67) {\(A_{\i}D_{\i}\)};
   \foreach \j/\s in {-1/-,1/+}{
     \node[draw=ink!65,fill=white,rounded corners=1.5pt,minimum width=9mm,minimum height=7mm] at (\x+\j*1.28,0.67) {\(U_{\i}^{\s}\)};
   }
 }
 \foreach \i/\x in {1/0,2/4.5}{
   \draw[teal,very thick] (\x+1.28,0.30) -- (\x+1.28,-0.26) -- (\x+3.22,-0.26) -- (\x+3.22,0.30);
   \node[fill=white,text=teal,inner sep=2.5pt] at (\x+2.25,-0.26) {edge \(\i\)};
   \node at (\x+2.25,-0.8) {\(Z_{b,\i}\;\;Z_{c,\i}\)};
 }
 \foreach \i/\x in {0/-1.28,3/10.28}{
   \draw[teal,thick] (\x,0.30) -- (\x,-0.09);
   \node[text=teal] at (\x,-0.26) {end \(\i\)};
   \node at (\x,-0.8) {\(Z_{b,\i}\;\;Z_{c,\i}\)};
 }
 \end{tikzpicture}
 \caption{The grouping for \(s=3\). Each vertex starts with its own tensor power of the twenty-party input. Each internal edge receives two ports and returns one group for each of \(b,c\). Joining the four \(b\)-groups gives \(B\), and likewise for \(C\). The three pairs \(A_vD_v\) stay local.}
 \label{fig:path}
\end{figure}

\subsection{The operators in order of application}

\paragraph{Vertex projections.}
First use \(P_\Omega\) at each vertex. Then apply the four disjoint filters below, where \(P_{J_r}\) denotes the typical projection on the registers of group \(r\) with labels in \(J\). The rightmost projection acts first.
\begin{align}
 W_1&=(P_{a_1}P_{b_1})P_{(ab)_1} P_{(cd)_1}P_{(abcd)_1},\notag\\
 W_2&=P_{a_2}P_{(ad)_2}P_{(bc)_2}P_{(abcd)_2},\notag\\
 W_3&=P_{c_3}P_{(ac)_3}P_{(abc)_3}P_{(abcd)_3},\notag\\
 W_4&=P_{(bd)_4}P_{(abd)_4}P_{(abcd)_4} .
 \label{eq:W}
\end{align}
For each row of Table~\ref{tab:rows}, \(W_r\) has a left factor \(W_{S,T}\) on \(S_rT_r\) satisfying
\begin{equation}\label{eq:Wbound}
 \op{\tr_{S_r} W_{S,T} W_{S,T}^\dagger}\preceq h(S_r\mid T_r).
\end{equation}
For a row using all four labels take \(W_{S,T}=W_r\). For a row using two labels take the left part through the pair projection, inclusive. For example the first two rows of group \(1\) use \((P_{a_1}P_{b_1})P_{(ab)_1}\), while the third uses \(W_1\) with the projection on \((cd)_1\) next to the full projection. In each case \eqref{eq:part} applies with the outer contractions acting separately on the two sides. For \(T=\varnothing\) use the rank bound. Thus one fixed sequence realizes all ten factorizations.

\paragraph{Grouping within a vertex.}
For each \(x\) use the filter
\begin{equation}\label{eq:nodeK}
 K_x=J_x P_{D_x}\Big(\bigotimes_{r=1}^4P_{x_r}\Big),\qquad
 J_a=J_d=\one,\quad J_x=P_{D_x^-}P_{D_x^+}\ \ (x=b,c).
\end{equation}
The control registers are untouched. Equation~\eqref{eq:part} in the two orders gives
\begin{align}
 \op{\tr_{D_x\setminus x_r}K_x^\dagger K_x}
   &\preceq h(D_x)-h(x_r),\label{eq:kback}\\
 \op{\tr_{D_x^\pm}K_x K_x^\dagger}
   &\preceq h(D_x)-h(D_x^\mp)\qquad(x=b,c).\label{eq:kforward}
\end{align}
In \eqref{eq:kback} drop \(J_x^\dagger J_x\le\one\) inside the compression. In \eqref{eq:kforward} drop the inner singleton projections.

\paragraph{Control test.}
On each internal edge apply
\begin{equation}\label{eq:F}
 F=P_{V^+V^-}(P_{V^+}\otimes P_{V^-})
\end{equation}
on the corresponding control parts. These tests commute with \(W_r,K_x\) at all vertices.

\paragraph{Grouping along edges.}
On each \(Z=Z_{x,e}\) use
\begin{equation}\label{eq:edgeH}
 H_Z=P_Z\Big(\bigotimes_{U\in\mathcal D(Z)}P_U\Big),
\end{equation}
where \(\mathcal D(Z)\) consists of the one or two data halves \(D_x^\pm\) in \(Z\). Identities act on the controls in the right factor. Again \eqref{eq:part} gives
\begin{equation}\label{eq:hback}
 \op{\tr_{Z\setminus U}H_Z^\dagger H_Z}\preceq h(Z)-h(U)
 \qquad(U\in\mathcal D(Z)).
\end{equation}
Here and below \(h(Z)\) refers to the corresponding set of labels \emph{and physical indices} of the original input. For example \(h(Z_{b,1})=h(E_b^+E_b^-)\).

In full, with vertex indices indicated, the operator and input are
\begin{align}
 N&=\Big(\prod_{x=b,c}\prod_{e=0}^s H_{Z_{x,e}}\Big)
   \Big(\prod_{e=1}^{s-1}F_e\Big)
   \Big(\prod_{v,x} K_{x,v}\Big)
   \Big(\prod_{v,r}W_{r,v}\Big)P_{\rm init},\label{eq:N}\\
 P_{\rm init}&=\bigotimes_{v=1}^s P_{\Omega,v},\qquad
 \eta=\omega^{\otimes s}.\notag
\end{align}
Figure~\ref{fig:stages} gives the order inside each filter. Factors within any single parenthesis of \eqref{eq:N} have disjoint supports. To compare different parentheses it helps to follow a single register. The complete list of filters touching it, in time order after \(P_{\rm init}\), is
\[
\begin{array}{r@{\quad}l}
 a_r^{(v)},d_r^{(v)} & W_{r,v}\ \longrightarrow\ K_{x,v}\quad (x=a,d\text{ respectively}),\\
 x_r^{(v)},\ x=b,c & W_{r,v}\ \longrightarrow\ K_{x,v}\ \longrightarrow\ H_{Z_{x,e}},\\
 x_\pm^{(v)},\ x=b,c & F_e\ \longrightarrow\ H_{Z_{x,e}}\quad\text{(internal edge)},\\
 x_\pm^{(v)},\ x=b,c & H_{Z_{x,e}}\quad\text{(free end)} .
\end{array}
\]
Here \(e=v-1\) for minus registers, including data with \(r=1,2\), and \(e=v\) for plus registers, including data with \(r=3,4\). Any reordering preserving these lists can be achieved by interchanging adjacent disjoint factors. Indeed, bring the next desired factor to the front of the remaining list. Every factor passed is disjoint from it, since a common register would fix their order. Repeat on the remaining list.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,
  stage/.style={draw=ink!65,fill=ink!4,rounded corners=1.4pt,
      minimum width=1.87cm, minimum height=0.57cm,inner sep=2pt},
  finish/.style={stage,draw=teal!90!black,fill=teal!7,thick},
  stagearrow/.style={->,>=stealth,draw=ink!85,line width=.62pt}]
 \node[anchor=west,ink] at (0,0.64) {\strut\textbf{Group filters}\quad \(r\) fixed in each row};
 \draw[stagearrow] (8.15,0.64) -- (12.85,0.64) node[midway,above,font=\footnotesize]{order of application};
 \foreach \r/\sep in {1/0,2/-0.74,3/-1.48,4/-2.22}{
   \node at (0.67,\sep) {\(W_{\r}\)};
   \node[stage] (p\r) at (2.6,\sep) {\(abcd\)};
 }
 \node[stage] (q1) at (5.55,0) {\(cd\)};
 \node[finish] (r1) at (8.5,0) {\(ab\)};
 \node[finish] (s1) at (11.45,0) {\(a\parallel b\)};
 \node[stage] (q2) at (5.55,-0.74) {\(bc\)};
 \node[finish] (r2) at (8.5,-0.74) {\(ad\)};
 \node[finish] (s2) at (11.45,-0.74) {\(a\)};
 \node[stage] (q3) at (5.55,-1.48) {\(abc\)};
 \node[finish] (r3) at (8.5,-1.48) {\(ac\)};
 \node[finish] (s3) at (11.45,-1.48) {\(c\)};
 \node[stage] (q4) at (5.55,-2.22) {\(abd\)};
 \node[finish] (r4) at (8.5,-2.22) {\(bd\)};
 \foreach \r in {1,2,3,4}{
    \draw[stagearrow] (p\r)--(q\r);
    \draw[stagearrow] (q\r)--(r\r);
 }
 \foreach \r in {1,2,3}{\draw[stagearrow] (r\r)--(s\r);}
 \draw[ink!30] (0,-2.74)--(13,-2.74);
 \node[ink,anchor=west] at (0,-3.13) {\textbf{Data and control filters}};
 \node at (0.67,-3.83) {\(K_x\)};
 \node[stage,minimum width=3.75cm] (k0) at (3.49,-3.83) {\(x_1\parallel x_2\parallel x_3\parallel x_4\)};
 \node[stage] (k1) at (7.13,-3.83) {\(D_x\)};
 \node[stage,minimum width=3.68cm] (k2) at (10.91,-3.83) {\(D_x^-\parallel D_x^+\) \ \scriptsize(\(x=b,c\))};
 \draw[stagearrow] (k0)--(k1);
 \draw[stagearrow] (k1)--(k2);
 \node at (0.67,-4.6) {\(F_e\)};
 \node[stage,minimum width=3.75cm] (f0) at (3.49,-4.6) {\(V_e^+\parallel V_{e+1}^-\)};
 \node[stage,minimum width=2.44cm] (f1) at (7.4,-4.6) {\(V_e^+ V_{e+1}^-\)};
 \draw[stagearrow] (f0)--(f1);
 \node at (0.67,-5.37) {\(H_Z\)};
 \node[stage,minimum width=3.75cm] (h0) at (3.49,-5.37) {\(U\) for \(U\in\mathcal D(Z)\)};
 \node[stage,minimum width=2.44cm] (h1) at (7.4,-5.37) {\(Z\)};
 \draw[stagearrow] (h0)--(h1);
\end{tikzpicture}
\caption{Read each row from left to right. A box names the system projected onto its typical subspace. In row \(W_r\), \(ab\) stands for \(a_rb_r\), for example. The thicker boxes give the final part used when \(ST\) consists of two labels. Four-label estimates use the entire row. The symbol \(\parallel\) separates disjoint projections. The last stage of \(K_x\) applies only to \(b,c\). The \(H_Z\) row starts with one or two disjoint projections, according to the number of data halves in \(Z\).}
\label{fig:stages}
\end{figure}

For the normalization of the output put
\[
 F_*=\prod_{e=1}^{s-1}F_e,\qquad
 p=\tr(N\eta N^\dagger),\qquad p_0=\tr(F_*\eta F_*^\dagger).
\]
Normalize the output as \(\nu=N\eta N^\dagger/p\) when \(p>0\).

\subsection{Two success probabilities}

\begin{lemma}\label{lem:prob}
For the test \eqref{eq:N} one has
\begin{equation}\label{eq:rates}
 p\succeq-(s-1)\mu,\qquad p_0\preceq-(s-1)\mu_0 .
\end{equation}
In particular \(p>0\) for all sufficiently large \(n\), and \(p_0/p\preceq\gamma\).
\end{lemma}
\begin{proof}
For the lower bound, absorb \(H_{Z_{b,0}},H_{Z_{c,0}}\) into the first vertex operations and \(H_{Z_{b,s}},H_{Z_{c,s}}\) into the last. These end filters are disjoint from all internal edge operations. Each vertex is now filtered by a fixed product of projections typical for its own input \(\omega\). By \eqref{eq:telescope} its two-port marginal \(\tau_v\) is \(o(1)\) in trace norm from the original one.

Apply Proposition~\ref{prop:path} with \(X=U^+\), \(Y=U^-\), and with edge contractions
\[
             A_e=H_{Z_{b,e}}H_{Z_{c,e}}F_e .
\]
Every projection making up \(A_e\) is typical on the same correlated reference \(\omega_{U^+U^-}\) relabelled onto the edge, so its product succeeds there with probability \(1-o(1)\). The probability on the product of vertex outputs is exactly \eqref{eq:pathtest}. This gives the stated lower bound.

For the upper bound on \(p_0\), trace out the last vertex first. On the preceding right control part, the effect of the last test is
\[
 \tr_{V^-}\big[F^\dagger F(\one\otimes\omega_{V^-})\big]
 \le \op{P_{V^-}\omega_{V^-}P_{V^-}}\,
       P_{V^+}(\tr_{V^-}P_{V^+V^-})P_{V^+}.
\]
This follows by cycling the \(V^-\) factors in the partial trace and using positivity, as in Lemma~\ref{lem:pass}. The norm has upper rate
\(-h(V^-)+h(V^+V^-)-h(V^+)=-\mu_0\).
Replace this effect by its norm times the identity. What remains is the same expression on one fewer vertex, since the original input is a product over vertices. Iteration proves the upper bound of \eqref{eq:rates}.

\end{proof}

\section{Entropy bounds on the output}\label{sec:finish}

Let \(g\) be the entropy function of \(\nu\), and let \(g_v\) be its restriction to \(A_v,B,C,D_v\) as before. We can now verify the two bounds of Section~\ref{sec:forms}.

For \eqref{eq:global}, the initial \(P_\Omega\) projections cap the operator norm of the product input at rate \(-s h(\Omega)\). Later contractions preserve this upper bound before normalization. Hence
\[
 G=S(\nu)\ge-\log_2\op{\nu}
 \ge n s h(\Omega)+\log_2 p-o(n).
\]
The lower bound in Lemma~\ref{lem:prob} gives \eqref{eq:global}. The remaining argument proves \eqref{eq:row}.

\subsection{A common normalization estimate}

Write \(N=MD\) with \(M\) acting on \(XY\), and \(D=D'F_*P_{\rm init}\) for a contraction \(D'\). Set \(u=(D\eta D^\dagger)_{XY}\). Then \(\nu_{XY}=MuM^\dagger/p\) and
\[
 \tr u\le\tr(F_*P_{\rm init}\eta P_{\rm init}F_*^\dagger)\le p_0
\]
by contractivity of \(D'\) and \(P_{\rm init}\eta P_{\rm init}\le\eta\). Lemma~\ref{lem:conditional} and \(p_0/p\preceq\gamma\) give
\begin{equation}\label{eq:normal}
 \limsup_{n\to\infty} n^{-1}g(X\mid Y)\le r+\gamma
 \quad\text{if}\quad \op{\tr_X MM^\dagger}\preceq r .
\end{equation}
In each factorization \(F_*\) moves past \(W,K\), which touch only data registers. It stays after \(P_{\rm init}\) and before all the \(H\)'s.

\subsection{The two-vertex construction \texorpdfstring{\((s=2)\)}{(s=2)}}\label{sec:twovertices}

We prove \(\Lambda_2\ge0\) first. Here \(m_2=3\), \((\alpha,\beta,u,z,w)=(3/2,1/2,1/2,1/2,0)\), and \(\gamma=\mu-\mu_0\). We follow \(b\mid a\) through the proof and collect the remaining terms in Table~\ref{tab:two}.

\paragraph{Input and output.}
At each of vertices \(1,2\) place one copy of \(\omega=\rho^{\otimes n}\). Write \(x_r^{(v)}\) for data register \(x_r\) at vertex \(v\), and abbreviate \(B_e=Z_{b,e}\), \(C_e=Z_{c,e}\) in this example. Thus
\[
\begin{array}{c@{\qquad}ccc}
 \toprule
 &\text{left end }0&\text{internal edge }1&\text{right end }2\\
 \midrule
 B_e&E^-_{b,1}&E^+_{b,1} E^-_{b,2}&E^+_{b,2}\\
 C_e&E^-_{c,1}&E^+_{c,1} E^-_{c,2}&E^+_{c,2}\\
 \bottomrule
\end{array}
\]
For instance \(B_1\) contains \(b_3^{(1)},b_4^{(1)},b_+^{(1)}\) and \(b_1^{(2)},b_2^{(2)},b_-^{(2)}\).
Each of \(A_1,D_1,A_2,D_2\) has four registers. Each of \(B=B_0B_1B_2\) and \(C=C_0C_1C_2\) has twelve. Together they contain all forty registers.

Put \(W_{1:4,v}=\prod_{r=1}^4 W_{r,v}\). Using the projection orders of Figure~\ref{fig:stages}, the full filter is
\[
 N=
 \underbrace{\prod_{e=0}^2 H_{B_e}H_{C_e}}_{H}
 F_1
 \underbrace{\prod_{v=1}^2\prod_{x=a,b,c,d} K_{x,v}}_{K}
 \underbrace{W_{1:4,1}W_{1:4,2}}_{W}
 P_{\rm init}.
\]
The control test \(F_1=P_{V_1^+V_2^-}(P_{V_1^+}\otimes P_{V_2^-})\) uses \(b_+^{(1)},c_+^{(1)},b_-^{(2)},c_-^{(2)}\).
Figure~\ref{fig:deps} tracks which operations must precede each of the six \(H\) filters.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=0.93cm,
  box/.style={draw=ink!70,fill=ink!4,rounded corners=2pt,inner sep=3pt,minimum height=.65cm},
  test/.style={box,draw=teal,fill=teal!6,thick},
  dep/.style={->,>=stealth,line width=.64pt,draw=ink},
  ctrl/.style={dep,densely dashed,draw=teal!90!black},
  tag/.style={font=\footnotesize,fill=white,inner sep=1pt}]
 \node[box] (p1) at (0,1.62) {\(P_{\Omega,1}\)};
 \node[box] (p2) at (0,-1.62) {\(P_{\Omega,2}\)};
 \node[box] (w1) at (2.55,1.62) {\(W_{1:4,1}\)};
 \node[box] (w2) at (2.55,-1.62) {\(W_{1:4,2}\)};
 \node[box] (ad1) at (5.44,2.25) {\(K_{a,1},K_{d,1}\)};
 \node[box] (ad2) at (5.44,-2.25) {\(K_{a,2},K_{d,2}\)};
 \node[box] (bc1) at (5.44,1.14) {\(K_{b,1},K_{c,1}\)};
 \node[box] (bc2) at (5.44,-1.14) {\(K_{b,2},K_{c,2}\)};
 \node[test] (f) at (5.44,0) {\(F_1\)};
 \node[test] (h0) at (9.45,1.24) {\(H_{B_0},H_{C_0}\)};
 \node[test] (h1) at (9.45,0) {\(H_{B_1},H_{C_1}\)};
 \node[test] (h2) at (9.45,-1.24) {\(H_{B_2},H_{C_2}\)};
 \foreach \v in {1,2}{
    \draw[dep] (p\v)--(w\v);
    \draw[dep] (w\v)--(ad\v);
    \draw[dep] (w\v)--(bc\v);
    \draw[dep] (bc\v.east)--(h1);
 }
 \draw[ctrl] (p1.south) |- (1.4,0.40) -- (f.west);
 \draw[ctrl] (p2.north) |- (1.4,-0.40) -- (f.west);
 \node[tag] at (2.38,0.52) {\(V^+_1\)};
 \node[tag] at (2.38,-0.52) {\(V^-_2\)};
 \draw[ctrl] (f)--(h1);
 \draw[dep] (bc1.east)--(h0.west);
 \draw[dep] (bc2.east)--(h2.west);
 \draw[ctrl] (p1.north) -- (0,2.94) -- (9.45,2.94) -- (h0.north);
 \draw[ctrl] (p2.south) -- (0,-2.94) -- (9.45,-2.94) -- (h2.south);
 \node[tag] at (2.4,2.94) {\(V^-_1\)};
 \node[tag] at (2.4,-2.94) {\(V^+_2\)};
 \foreach \v/\y in {1/2.25,2/-2.25}{
   \draw[dep] (ad\v.east) -- (7.6,\y) node[right]{\(A_{\v},D_{\v}\)};
 }
 \foreach \e in {0,1,2}{
   \draw[dep] (h\e.east) -- ++(0.68,0) node[right]{\(B_{\e},C_{\e}\)};
 }
\end{tikzpicture}
\caption{Two-vertex dependencies. Solid arrows carry data and dashed arrows carry controls. Commas group disjoint filters. For arrows between pairs, match \(b\) to \(B\) and \(c\) to \(C\). Only the two central \(H\)'s depend on \(F_1\).}

\label{fig:deps}
\end{figure}

\paragraph{One edge.}
Move the disjoint end filters past \(F_1,H_{B_1},H_{C_1}\), keeping them after the \(K\)'s. The vertices are still independent. By \eqref{eq:telescope} the two internal port states \(\tau_\pm\) are \(o(1)\) in trace norm from \(\omega_{U^\pm}\). Thus, for \(J=H_{B_1}H_{C_1}F_1\),
\[
 p=\tr[J(\tau_+\otimes\tau_-)J^\dagger].
\]
Take \(G_\pm\) from Lemma~\ref{lem:mass} and put \(G_*=G_+\otimes G_-\). On the correlated reference, with \(P=P_{U^+U^-}\), \eqref{eq:telescope} and \eqref{eq:typ} give
\[
 1-o(1)=\tr[JG_*P\omega_{U^+U^-}PG_*J^\dagger]
 \le 2^{-nh(U^+U^-)+o(n)}\tr(JG_*J^\dagger).
\]
On the product input the two lower bounds of Lemma~\ref{lem:mass} therefore yield
\[
 p\ge 2^{-n[h(U^+)+h(U^-)]-o(n)}\tr(JG_*J^\dagger)\succeq-\mu .
\]
For \(p_0\) the separate control projections cap the norm of the product marginal at rate \(-h(V^+)-h(V^-)\), and the joint projection has rank of upper rate \(h(V^+V^-)\). Hence \(p_0\preceq-\mu_0\). We obtain
\[
 \liminf_n G/n\ge 2h(\Omega)-\mu,\qquad
 \limsup_n n^{-1}\log_2(p_0/p)\le\mu-\mu_0=\gamma .
\]

\paragraph{Which factors can move?}
Consider \(g_1(b\mid a)=g(B_0B_1B_2\mid A_1)\). We first bound \(g(B_0B_1\mid A_1)\) and then add \(B_2\). For the first bound mark
\begin{align*}
 W_*&=(P_{a_1^{(1)}}P_{b_1^{(1)}})P_{a_1^{(1)} b_1^{(1)}},&
 K_*&=K_{a,1}K_{b,1},&
 H_*&=H_{B_0}H_{B_1}.
\end{align*}
Write \(W=W_* W'\), \(K=K_* K'\), \(H=H_* H'\). Here \(W'\) includes the earlier \(abcd\) and \(cd\) projections of \(W_{1,1}\) and the seven other group filters. Figure~\ref{fig:swap} starts with \(N=H_*H' F_1 K_*K'W_*W'P_{\rm init}\). Both earlier projections stay to the right of \(W_*\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.52cm,y=1.16cm,font=\small,
 gate/.style={draw=black!42,fill=black!2,minimum height=.52cm,minimum width=1.13cm,rounded corners=1pt,inner sep=2pt},
 kept/.style={gate,draw=teal!90!black,fill=teal!7,line width=.85pt},
 ctl/.style={gate,draw=ink,fill=ink!6},
 track/.style={draw=black!45,thin},
 move/.style={draw=ink,thick,->,>=stealth,preaction={draw=white,line width=3pt}}]
 \foreach \r/\p/\f/\w/\W/\k/\K/\hpos/\hh in {
  0/1/6/2/3/4/5/7/8,
  1/1/2/3/4/5/6/7/8,
  2/1/2/3/5/4/6/7/8,
  3/1/2/3/6/4/7/5/8}{
   \node[gate] (p\r) at (\p,-\r) {\(P_{\rm init}\)};
   \node[ctl]  (f\r) at (\f,-\r) {\(F_1\)};
   \node[gate] (w\r) at (\w,-\r) {\(W'\)};
   \node[kept] (u\r) at (\W,-\r) {\(W_*\)};
   \node[gate] (k\r) at (\k,-\r) {\(K'\)};
   \node[kept] (v\r) at (\K,-\r) {\(K_*\)};
   \node[gate] (h\r) at (\hpos,-\r) {\(H'\)};
   \node[kept] (z\r) at (\hh,-\r) {\(H_*\)};
 }
 \node[anchor=east] at (0.49,0) {initial};
 \node[anchor=east] at (0.49,-1) {(i)};
 \node[anchor=east] at (0.49,-2) {(ii)};
 \node[anchor=east] at (0.49,-3) {(iii)};
 \foreach \a/\b in {0/1,1/2,2/3}{
  \foreach \c in {p,f,w,u,k,v,h,z}{
   \draw[track] (\c\a.south)--(\c\b.north);
  }
 }
 \draw[move] (f0.south)--(f1.north);
 \draw[move] (k1.south)--(k2.north);
 \draw[move] (h2.south)--(h3.north);
 \draw[ink,thick] (0.65,-3.37)--(5.35,-3.37) node[midway,below]{\(D=H'K'W'F_1P_{\rm init}\)};
 \draw[teal,thick] (5.65,-3.37)--(8.35,-3.37) node[midway,below]{\(M=H_*K_*W_*\)};
\end{tikzpicture}
\caption{Four schedules for the same \(N\), read left to right. An arrow moves a factor earlier in time. The three moves (i)--(iii) cross only disjoint supports. Thick frames mark the three factors that end up acting last. In operator notation the bottom line is \(N=MD\).}
\label{fig:swap}
\end{figure}

\begin{enumerate}\setlength{\itemsep}{1pt}
 \item[(i)] Move \(F_1\) before all \(W,K\). These act on data only. \(F_1\) stays after \(P_{\rm init}\) and before \(H_{B_1},H_{C_1}\).
 \item[(ii)] Move \(K'\) before \(W_*\). The only \(K\)'s touching \(a_1^{(1)}\) or \(b_1^{(1)}\) are \(K_{a,1},K_{b,1}\), both marked.
 \item[(iii)] Move \(H'=H_{B_2}H_{C_0}H_{C_1}H_{C_2}\) before \(W_*,K_*\). Its registers contain none of the \(a,b\) data at vertex \(1\). The order between \(K'\) and \(H_*\) is preserved. In particular \(K_{b,2}\) stays before \(H_{B_1}\), since they share \(b_1^{(2)},b_2^{(2)}\).
\end{enumerate}
Consequently \(N=MD\) with \(M=H_*K_*W_*\) acting on \(A_1B_0B_1\) and \(D=H'K'W'F_1P_{\rm init}\). The earlier factor \(D\) may still touch these three systems. This is why \eqref{eq:normal} was formulated for a factorization of \(N\).

\paragraph{Tracing the marked factors.}
For \(x=b,c\) put
\[
 k_{x,e}=h(Z_{x,e}),\qquad
 l_x=h(D_x^-),\quad r_x=h(D_x^+),\quad
 d_x=h(D_x)-l_x-r_x .
\]
In particular \(b_x=2d_x+k_{x,0}+k_{x,1}+k_{x,2}\) at \(s=2\).
We apply Lemma~\ref{lem:pass} twice. The system traced out grows from \(b_1^{(1)}\) to \(D_{b,1}\) and finally to \(B_0B_1\). The respective contributions to the upper rate of \(\op{\tr_{B_0B_1}MM^\dagger}\) are
\[
 \begin{array}{c@{\qquad}l@{\qquad}l}
 W_*& h(b_1\mid a_1)&\text{by \eqref{eq:Wbound}},\\
 K_*& h(D_b)-h(b_1)&\text{by \eqref{eq:kback}},\\
 H_*& (k_{b,0}-l_b)+(k_{b,1}-r_b)&\text{by \eqref{eq:hback}} .
 \end{array}
\]
The \(a\) filter acts on the conditioning side and enters only through contractivity. By \eqref{eq:normal},
\begin{equation}\label{eq:two-local}
 \limsup_n \frac{g(B_0B_1\mid A_1)}n
 \le h(b_1\mid a_1)-h(b_1)+d_b+k_{b,0}+k_{b,1}+\gamma .
\end{equation}

For the missing end, mark \(M'=H_{B_1}H_{B_2}K_{b,2}\). All remaining \(H\)'s avoid \(D_{b,2}\), so these three factors can act last, in the order \(K_{b,2}\) followed by the two disjoint \(H\)'s. Trace out \(D_{b,2}^+\) in \eqref{eq:kforward}, then use \eqref{eq:hback} to extend it to \(B_2\). The \(H_{B_1}\) filter acts on the conditioning side. This gives
\begin{equation}\label{eq:two-end}
 \limsup_n \frac{g(B_2\mid B_1)}n
 \le \big[h(D_b)-l_b\big]+(k_{b,2}-r_b)+\gamma
 =d_b+k_{b,2}+\gamma .
\end{equation}
The two bounds refer to the same output. By the chain rule and strong subadditivity,
\[
 g(B\mid A_1)\le g(B_0B_1\mid A_1)+g(B_2\mid B_1).
\]
Adding \eqref{eq:two-local} and \eqref{eq:two-end} therefore gives \(h(b_1\mid a_1)-h(b_1)+b_b+2\gamma=c_1(b,a)\) as the upper rate.

\paragraph{Changing the vertex and the row.}
At vertex \(2\) the adjacent pair is \(B_1B_2\) and the missing end is \(B_0\). In the two bounds replace \(k_{b,0}+k_{b,1}\) by \(k_{b,1}+k_{b,2}\), and \(k_{b,2}\) in the second bound by \(k_{b,0}\). The latter bound uses \(K_{b,1}\) with its minus half traced out. This changes \(h(D_b)-l_b\) to \(h(D_b)-r_b\) and the end contribution to \(k_{b,0}-l_b\). The sum is unchanged.

Table~\ref{tab:two} specifies the marked factors for every term. At the chosen vertex \(v\), take the indicated final part of \(W_{r,v}\), then the \(K\)'s for all labels in \(ST\), then the two adjacent \(H\)'s for each of the listed shared labels. The same three moves work because the unused \(K\)'s avoid \(S_rT_r\) there and the unused \(H\)'s avoid all the selected data. A shared label in \(T\) can be enlarged to both vertices directly by strong subadditivity. For a shared label in \(S\) use the indicated end estimate, replacing \(b\) by \(c\) when required.

For instance, the row \(ab\mid cd\) at vertex \(1\) uses the entire filter \(W_{1,1}\). Its final operator for the adjacent systems is
\[
 M''=H_{B_0}H_{B_1}H_{C_0}H_{C_1}
          \Big(\prod_{x=a,b,c,d}K_{x,1}\Big) W_{1,1}.
\]
Here \(H_{C_0},H_{C_1}\) are required in the factorization because \(K_{c,1}\) touches both their supports. They act on the conditioning side of Lemma~\ref{lem:pass}. In particular,
\[
 g_1(ab\mid cd)
 \le g(A_1B_0B_1\mid C_0C_1D_1)+g(B_2\mid B_1).
\]
Strong subadditivity removes \(C_2\) from the conditioning set in the upper bound. Only \(B_2\) needs a separate estimate. With \eqref{eq:two-end} the upper rate is therefore
\[
 h(a_1b_1\mid c_1d_1)+h(D_a)-h(a_1)+b_b-h(b_1)+2\gamma .
\]

\clearpage

\begin{table}[htbp]
\centering
\caption{The two-vertex calculation. Pair names in column three select the thick boxes of Figure~\ref{fig:stages}. The \(H\) column gives the labels for the adjacent filters. The end column gives the label requiring a second estimate. The zero-weight row is included to show the specialization.}
\label{tab:two}
\begin{tabular}{ccccccc}
 \toprule
 \(r\)&\(S\mid T\)&part of \(W_r\)&\(K\) labels&\(H\) labels&end&\(2\lambda\)\\
 \midrule
 1& \(a\mid b\)&\(ab\)&\(ab\)&\(b\)&--&2\\
 1& \(b\mid a\)&\(ab\)&\(ab\)&\(b\)&\(b\)&1\\
 1& \(ab\mid cd\)&full&\(abcd\)&\(bc\)&\(b\)&1\\
 2& \(d\mid a\)&\(ad\)&\(ad\)&--&--&1\\
 2& \(ad\mid bc\)&full&\(abcd\)&\(bc\)&--&0\\
 3& \(a\mid c\)&\(ac\)&\(ac\)&\(c\)&--&1\\
 3& \(ac\mid\varnothing\)&\(ac\)&\(ac\)&\(c\)&\(c\)&2\\
 3& \(d\mid abc\)&full&\(abcd\)&\(bc\)&--&4\\
 4& \(bd\mid\varnothing\)&\(bd\)&\(bd\)&\(b\)&\(b\)&1\\
 4& \(c\mid abd\)&full&\(abcd\)&\(bc\)&\(c\)&1\\
 \bottomrule
\end{tabular}
\end{table}

\paragraph{The resulting inequality.}
With \(m_2=3\), Lemma~\ref{lem:rows} gives \(3G\le\Phi_2(g_1)+\Phi_2(g_2)\). Divide by \(n\) and apply the two sets of row bounds to obtain
\[
 3[2h(\Omega)-\mu]\le \sum_{(r,S,T,\lambda)}2\lambda\,c_r(S,T).
\]
The last column sums to \(14\). Each row uses \eqref{eq:normal} once for the adjacent systems. The five rows with a missing end use it once more, with total weight \(1+1+2+1+1=6\). The normalization term is thus \(20\gamma\).
Collecting the terms gives the following form in the original input entropies. Write
\begin{align*}
 \mathcal I={}&4 I_h(a_1:b_1)+I_h(a_1b_1:c_1d_1)+I_h(a_2:d_2)\\
              &+3 I_h(a_3:c_3)+4 I_h(d_3:a_3b_3c_3)
               +I_h(b_4:d_4)+I_h(c_4:a_4b_4d_4).
\end{align*}
The weights of \(a,d\) in the estimated sets \(S\) are each \(6\), while those of \(b,c\) are each \(3\). Thus \(\Lambda_2(h)\ge0\) reads
\begin{equation}\label{eq:two-explicit}
 6h(\Omega)+\mathcal I
 \le 6[h(D_a)+h(D_d)]+3(b_b+b_c)+3\mu+20(\mu-\mu_0).
\end{equation}
Group \(1\) contributes \(4I_h(a_1:b_1)+I_h(a_1b_1:c_1d_1)\) to \(\mathcal I\), using \(h(a_1)+h(b_1)-h(a_1b_1\mid c_1d_1)=I_h(a_1:b_1)+I_h(a_1b_1:c_1d_1)\) in its third row.
\par On the witness \(\ie v_*\) of Proposition~\ref{prop:irr}, \(h(\Omega)=4\), \(b_b=b_c=h(D_a)=h(D_d)=2\), and \(\mu=\mu_0=3\). The seven terms of \(\mathcal I\) give \(4+3+1+3+8+1+2=22\). Equation~\eqref{eq:two-explicit} would require
\[
  \underbrace{6\cdot4+22}_{46}\ \le\
  \underbrace{6\cdot4+3\cdot4+3\cdot3+20\cdot0}_{45}.
\]
This is exactly the unit violation of \(M_1\ge0\).

\clearpage
\subsection{The general path at a single vertex}

We return to arbitrary \(s\). The two-vertex argument needed a single estimate for each missing end. Now we iterate that estimate along each side of the chosen vertex.

For vertex \(v\) abbreviate
\[
 \widehat a=A_v,\quad \widehat d=D_v,\quad
 \widehat x=Z_{x,v-1}Z_{x,v}\quad(x=b,c),
\]
extending the hat to sets by concatenation. For \(x=b,c\) define
\[
 k_{x,e}=h(Z_{x,e}),\quad
 l_x=h(D_x^-),\quad r_x=h(D_x^+),\qquad
 b_{x,v}=h(D_x)+k_{x,v-1}-l_x+k_{x,v}-r_x.
\]
For \(x=a,d\) put \(b_{x,v}=h(D_x)\).
We claim
\begin{equation}\label{eq:vertexlocal}
 \limsup_n n^{-1}g(\widehat S\mid\widehat T)
 \le h(S_r\mid T_r)+\sum_{x\in S}[b_{x,v}-h(x_r)]+\gamma .
\end{equation}

Fix a row of Table~\ref{tab:rows}. Take for \(M\), in order of application,
\begin{enumerate}
 \item the left factor \(W_{S,T}\) at vertex \(v\) from \eqref{eq:Wbound},
 \item \(K_x\) at \(v\) for all \(x\in ST\),
 \item both adjacent \(H\) filters for each \(x\in ST\cap\{b,c\}\).
\end{enumerate}
This is a left factor of \(N\). The support check in Figure~\ref{fig:swap} works at any vertex. To see this, first move the selected \(H\)'s to the far left. Every remaining \(H\) is disjoint from the selected \(K\)'s and \(W_{S,T}\). The other \(K\)'s are disjoint from \(W_{S,T}\), and the other groups' \(W\)'s commute with it. The unused right part of the same \(W_r\) stays in \(D\). Some operations in \(D\) may act on \(\widehat S\widehat T\), as allowed in \eqref{eq:normal}.

Begin with \eqref{eq:Wbound}. Apply Lemma~\ref{lem:pass} to the \(K\) layer, going from \(S_r,T_r\) to all the data of the respective labels at \(v\).
By \eqref{eq:kback} this adds \(\sum_{x\in S}[h(D_x)-h(x_r)]\) to the partial trace rate. Apply the lemma again to the \(H\) layer, now going from those data to \(\widehat S,\widehat T\).
For \(x\in S\cap\{b,c\}\), the two data halves belong to separate edges. The two partial trace bounds \eqref{eq:hback} add \(k_{x,v-1}-l_x+k_{x,v}-r_x\). These estimates multiply across distinct labels since the filters act on separate factors. This proves \eqref{eq:vertexlocal} by \eqref{eq:normal}.

\subsection{From adjacent edges to the path}

For each \(x=b,c\) and vertex \(j\), the two directed estimates are
\begin{align}
 \limsup_n n^{-1}g(Z_{x,j}\mid Z_{x,j-1})
 &\le h(D_x)-l_x+k_{x,j}-r_x+\gamma,\notag\\
 \limsup_n n^{-1}g(Z_{x,j-1}\mid Z_{x,j})
 &\le h(D_x)-r_x+k_{x,j-1}-l_x+\gamma .
 \label{eq:directed}
\end{align}
Here take \(M\) to consist of \(K_x\) at \(j\) followed by the two incident \(H\)'s. As above, the remaining \(H\)'s are disjoint from this \(K_x\), and all other \(K\)'s commute with it. For the first direction use \eqref{eq:kforward} on the plus half. Lemma~\ref{lem:pass} and \eqref{eq:hback} add the cost \(k_{x,j}-r_x\) of enlarging the plus half to its edge. Use \eqref{eq:normal}. The second direction interchanges the halves.

To bound \(g_v(S\mid T)\), first enlarge \(\widehat T\) to all of its output systems, which only reduces conditional entropy. For each \(x\in S\cap\{b,c\}\), append the remaining edge systems one at a time from the two edges at \(v\) out toward the ends. At each step the chain rule and strong subadditivity bound the increment by the corresponding directed conditional entropy in \eqref{eq:directed}, since the preceding edge is already present.
Every vertex except \(v\) is used once for this \(x\), and every edge other than the two initially present is added once. The cost for \(x\), counting \(b_{x,v}\) from \eqref{eq:vertexlocal}, is
\[
 s[h(D_x)-l_x-r_x]+\sum_{e=0}^s k_{x,e}+(s-1)\gamma
 = b_x+(s-1)\gamma .
\]
Including the single \(\gamma\) in \eqref{eq:vertexlocal} proves \eqref{eq:row}.

\paragraph{A row on three vertices.}
Take \(s=3\), \(v=2\) and the row \(r=1,\ S=b,\ T=a\). The target quantity is \(g(B\mid A_2)\). At vertex \(2\) use the factor \((P_{a_1}P_{b_1})P_{(ab)_1}\) of \(W_1\). In \eqref{eq:vertexlocal} the data filter \(K_b\) adds \(h(D_b)-h(b_1)\), and the two adjacent edge filters add \(k_{b,1}-l_b+k_{b,2}-r_b\).
Suppressing the label \(b\) on the \(Z\)'s, the chain rule gives
\[
 g(B\mid A_2)
 \le g(Z_1 Z_2\mid A_2)+g(Z_0\mid Z_1)+g(Z_3\mid Z_2).
\]
Write \(d_b=h(D_b)-l_b-r_b\). After division by \(n\), the three upper rates from \eqref{eq:vertexlocal} and \eqref{eq:directed} are
\[
 \begin{array}{rl}
 Z_1 Z_2\mid A_2 & h(b_1\mid a_1)-h(b_1)+d_b+k_{b,1}+k_{b,2}+\gamma,\\
 Z_0\mid Z_1 & d_b+k_{b,0}+\gamma,\\
 Z_3\mid Z_2 & d_b+k_{b,3}+\gamma .
 \end{array}
\]
Each vertex contributes \(d_b\) once, and each edge or end contributes its own \(k_{b,e}\) once. The sum is exactly \(h(b_1\mid a_1)+b_b-h(b_1)+3\gamma=c_1(b,a)\).

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Apply Lemma~\ref{lem:rows} to the single output \(\nu\). All the weights in Table~\ref{tab:rows} are nonnegative, including \(w=0\) at \(s=2\). Divide \eqref{eq:cover} by \(n\), then apply \eqref{eq:global} and \eqref{eq:row}. This gives
\[
 m_s[s h(\Omega)-(s-1)\mu]\le s\sum_{(r,S,T,\lambda)}\lambda c_r(S,T).
\]
Thus \(\Lambda_s\ge0\) for every finite-dimensional input. Linearity extends this inequality to the closure \(\Q_{20}\) for each fixed \(s\). Section~\ref{sec:forms} proved balance and the restriction identity.
\end{proof}

This completes the nonpolyhedrality proof. For each \(\Lambda_s\) we took tensor powers of a fixed input on a fixed finite path. Only after passing each linear inequality to the closure do we vary \(s\) in Section~\ref{sec:geom}. The resulting family acts on one finite-dimensional space of entropy vectors.

\clearpage
\section{A twelve-party separation}\label{sec:result}

The case \(s=2\) of Theorem~\ref{thm:lift} gives a balanced twenty-party form restricting to the Zhang--Yeung inequality \(M_1\ge0\). We now give a second form with the same restriction on twelve parties. It is unbalanced, and its proof dispenses with preparing a joint output. We use the typical projections and the spectral estimate of Lemma~\ref{lem:mass}.

We use fresh register names. Write \(S\) for the entropy function of the state being discussed, and put
\[
 \dd(J,K)=S(J\given K)+S(K\given J).
\]
Both summands and their sum can have either sign.

\subsection{The inequality and the violating point}

Arrange the parties in two rows. The first four entries of row \(i\) form \(L_i\). The last two columns together form \(L_0\). The lower-case letters label the parties for use in the separation argument.
\[
\begin{array}{c@{\qquad}cccc@{\qquad}cc}
 \toprule
 i & \multicolumn{4}{c}{L_i}& \multicolumn{2}{c}{\text{part of } L_0}\\
 \midrule
 1 & A_1\,(a) & B_1\,(b) & X_1\,(c) & X_1'\,(c) & Y_1\,(c) & Y_1'\,(c)\\
 2 & A_2\,(a) & B_2\,(b) & X_2\,(d) & X_2'\,(d) & Y_2\,(d) & Y_2'\,(d)\\
 \bottomrule
\end{array}
\]
Thus the disjoint blocks are
\[
 L_1=A_1B_1X_1X_1',\quad L_2=A_2B_2X_2X_2',\quad
 L_0=Y_1Y_1'Y_2Y_2'.
\]
Two more systems will enter through their mutual information. Set
\[
 U=A_1B_1A_2B_2,\qquad
 E=E_1F_1E_2F_2=X_1X_1'Y_1Y_1',
\]
where \((E_1,F_1,E_2,F_2)=(X_1,X_1',Y_1,Y_1')\).
The theorem imposes no relation between similarly labelled registers.

\begin{theorem}[Twelve-party inequality]\label{thm:twelve}
Every state on these twelve parties satisfies
\begin{align}
 S(L_0)+S(L_1)+S(L_2)
 &\le 3 I(U:E)\notag\\
 &\quad+\sum_{i=1}^2\big[\dd(X_i,X_i')+\dd(Y_i,Y_i')+\dd(X_i,Y_i)\big]\notag\\
 &\quad+\sum_{i=1}^2\big[S(A_i\given E_i)+S(X_i\given A_i)
                       +S(B_i\given F_i)+S(Y_i\given B_i)\big].
 \label{eq:twelve}
\end{align}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:cone} from Theorem~\ref{thm:twelve}]
Use the function \(v_*\) from Proposition~\ref{prop:irr}, equal to \(2\) on singletons, \(3\) on pairs except \(cd\), and \(4\) on \(cd\) and all larger sets. Define \(h(J)=v_*(\pi J)\) using the labels in the table. As before, this gives a monotone submodular point of the basic cone.

Each \(L_j\) has value \(4\). The mutual information is \(3+2-4=1\), every \(\dd\) vanishes and the eight final terms are each \(1\).
Thus \eqref{eq:twelve} reads
\[
                         12\ \le\ 3+0+8=11 .
\]
By linearity the inequality extends to the closure of the entropy vectors. For \(m>12\), apply it to a twelve-party marginal and extend \(h\) by ignoring the extra parties.
\end{proof}

For any function of the labels, the right side minus the left side of \eqref{eq:twelve} is \(M_1\). This follows from the calculation below. Its slack on the physical registers increases by \(2u\) on adjoining an independent state of entropy \(u\) to \(X_1\).

\subsection{Comparison over a common marginal}\label{sec:two}
The terms involving \(E\) or its parts in \eqref{eq:twelve} can be evaluated on a separate state. All that matters is agreement on \(U\). We state this comparison for any number of rows.

Let \(k\ge 2\). Consider states \(\rho\) and \(\sigma\) on the following systems, with all registers outside \(U\) on separate tensor factors.
\begin{equation}\label{eq:systems}
\begin{array}{c@{\quad}c@{\qquad}c}
 &\text{common system } U & \text{other registers}\\
 \midrule
 \rho & (A_iB_i)_{i=1}^k & (X_iX_i'Y_iY_i')_{i=1}^k\\
 \sigma & (A_iB_i)_{i=1}^k & E=(E_iF_i)_{i=1}^k .
\end{array}
\end{equation}
As before put \(L_i=A_iB_iX_iX_i'\) and \(L_0=\prod_iY_iY_i'\), where a product of systems denotes concatenation. For each \(i\) let
\begin{align*}
 a_i &= S_\sigma(A_i\given E_i)+S_\rho(X_i\given A_i),&
 b_i &= S_\sigma(B_i\given F_i)+S_\rho(Y_i\given B_i),\\
 d_i &= \dd_\rho(X_i,X_i')+\dd_\rho(Y_i,Y_i'),&
 D_i &= \dd_\rho(X_i,Y_i).
\end{align*}
We omit the state subscript when the registers determine it.

\begin{theorem}[Common marginal]\label{thm:comparison}
If \(\rho_U=\sigma_U\), then
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \sum_{j=0}^k S_\rho(L_j)
 \ \le\ (k+1)I_\sigma(U:E)+\sum_{i=1}^k(a_i+b_i+D_i+d_i).}
\end{equation}
\end{theorem}

For Theorem~\ref{thm:twelve}, take \(\rho\) to be the given state and \(\sigma\) its \(UE\) marginal, relabelling the four registers of \(E\) onto fresh tensor factors for the comparison. This ensures agreement on \(U\) for every input. More generally start with any state on \(8k-4\) parties. Take its marginal on the first \(6k\) registers for \(\rho\). For \(\sigma\), retain \(U\) and use \(X_1,X_1',Y_1,Y_1'\) followed by the remaining \(2k-4\) parties as \(E_1,F_1,\ldots,E_k,F_k\).

\subsection{Restriction to the Zhang--Yeung inequalities}\label{sec:zy}

Let \(\pi\) assign labels \(a,b,c_i,c_i,c_i,c_i\) to row \(i\) and \(c_1\) to every extra party. For any function \(f\) on sets of these \(k+2\) labels, evaluate \eqref{eq:main} at \(h(J)=f(\pi J)\). Write \(C=c_1\cdots c_k\) and \(\TC(c_1,\ldots,c_k)=\sum_i f(c_i)-f(C)\).
The right side minus the left side is
\begin{equation}\label{eq:zygeneral}
 I(ab:c_1)+k I(a:b\given c_1)+\sum_i I(a:b\given c_i)
             +\TC(c_1,\ldots,c_k)-k I(a:b).
\end{equation}
Here \(I(a:b\given c)=f(a\given c)+f(b\given c)-f(ab\given c)\).
Indeed \(D_i=d_i=0\), and the cancellations use
\begin{align*}
 f(a\given c_1)+f(b\given c_1)&=f(ab)-I(ab:c_1)+I(a:b\given c_1),\\
 f(c_i\given a)+f(c_i\given b)-f(abc_i)
    &=f(c_i)-f(ab)+I(a:b\given c_i)-I(a:b).
\end{align*}
This is the form of Zhang and Yeung \cite[Theorem~5, Eq.~(27)]{ZY}. At \(k=2\), with \(c_1=c,c_2=d\), nonnegativity is precisely
\begin{equation}\label{eq:zy}
 I(a:b)\le 2I(a:b\given c)+I(a:c\given b)+I(b:c\given a)
            +I(a:b\given d)+I(c:d)
\end{equation}
by the chain rule, as in \cite[Theorem~3]{DFZ}.
For classical random variables one may give each register a deterministic copy of its label, so Theorem~\ref{thm:comparison} also proves these classical inequalities.

\begin{proposition}\label{prop:gap}
For every \(k\ge 2\), a monotone submodular function violates the \(8k-4\) party inequality by \(k-1\).
\end{proposition}
\begin{proof}
If \(J\subseteq C\) and \(s=|J|\), set
\[
 f(J)=2s,\qquad f(aJ)=f(bJ)=k+s,\qquad
 f(abJ)=2k-\mathbf 1_{\{s=0\}} .
\]
A new \(c_i\) contributes \(2\) in the absence of \(a,b\), \(1\) with exactly one present, and \(\mathbf 1_{\{s=0\}}\) with both present.
The gain from \(a\) is \(k-s\) without \(b\) and \(k-s-\mathbf 1_{\{s=0\}}\) with \(b\), and likewise for \(b\). These gains are nonnegative and decrease weakly under inclusion. Pull back by \(\pi\) as before. In \eqref{eq:zygeneral} the conditional informations and total correlation vanish, while \(I(ab:c_1)=I(a:b)=1\).
\end{proof}

\section{A classical proof and the missing joint state}\label{sec:classical}

In Lemma~\ref{lem:average} the auxiliary systems live on a joint state and we pay for imperfect conditional independence. Here we can eliminate the joint state altogether. We first isolate the single cancellation in a classical proof that the matrix argument will have to reproduce.

\subsection{The overlapping subsystems}

Put
\[
 Z_i=X_iY_i,\qquad V=Z_1\cdots Z_k,\qquad
 J_0=V,\quad J_i=A_iB_iZ_i \quad(1\le i\le k).
\]
The \(J_i\) with \(i>0\) are disjoint, but \(J_0\cap J_i=Z_i\). Define
\begin{align}
 r_0&=S(L_0)-\sum_i\big[S(Y_i'\given Y_i)+S(X_i\given X_i')\big],\notag\\
 r_i&=S(L_i)-S(X_i'\given X_i)-S(Y_i\given Y_i') .
 \label{eq:r}
\end{align}
Then \(\sum_j r_j=\sum_j S(L_j)-\sum_i d_i\).

The basic inequalities give \(r_j\le S(J_j)\).
For instance, removing \(X_i'\) from \(L_i\) decreases entropy by at most \(S(X_i'\given X_i)\), by strong subadditivity. Adding \(Y_i\) to \(A_iB_iX_i\) decreases it by at most \(S(Y_i\given Y_i')\), by weak monotonicity. The same argument removes all \(Y_i'\) from \(L_0\) and adds all \(X_i\).
In the quantum proof we will need these estimates for the negative logarithm of the largest eigenvalue, simultaneously on one approximation to \(\rho_{UV}^{\otimes n}\).

\subsection{Splitting a conditional entropy}

Suppose there is a state \(\omega_{UVE}\) with marginals \(\rho_{UV},\sigma_{UE}\) and \(I_\omega(V:E\given U)=0\).
Classically one takes the product of the two conditional distributions given \(U\) and averages over \(U\).
Set
\[
 t=I(U:E),\quad p_i=S(Y_i\given X_i),\quad q_i=S(X_i\given Y_i),
 \qquad z_i=S_\omega(B_i\given Y_iE).
\]
The chain rule gives \(I_\omega(UV:E)=t\), hence
\(S(J_j)\le t+S_\omega(J_j\given E)\) for every \(j\).
The two relevant orders of the chain rule now give
\begin{align}
 S_\omega(J_i\given E)
 &\le S(A_i\given E_i)+S(X_i\given A_i)+S(Y_i\given X_i)+z_i
      =a_i+p_i+z_i,\label{eq:class-low}\\
 S_\omega(V\given E)
 &\le \sum_i\big[S_\omega(Y_i\given E)+q_i\big]
 \le \sum_i(b_i-z_i+q_i).\label{eq:class-high}
\end{align}
For the last step we used
\[
 S_\omega(Y_i\given E)+z_i=S_\omega(B_iY_i\given E)
 \le S(B_i\given F_i)+S(Y_i\given B_i)=b_i .
\]
Adding cancels every \(z_i\). Since \(p_i+q_i=D_i\), this proves \eqref{eq:main} in the stated case.

\paragraph{What survives without the extension.}
The terms \(z_i\) require \(B_i,Y_i\) and \(E\) to occur in one state.
Instead we couple two filters, one on \(B_iY_i\) and one on \(B_iF_i\), and trace over \(B_i\). This leaves a positive operator \(H_i\) on \(Y_iF_i\).
In the diagonal case with indicator filters, its entry at \((y,f)\) counts the \(b\)'s passing both tests. A threshold on that count plays the role of a bound on the size of a conditional set.

In the operator argument, a threshold \(\lambda_i\) contributes a factor of \(\lambda_i\) in the estimate corresponding to \eqref{eq:class-low} and \(1/\lambda_i\) in the estimate corresponding to \eqref{eq:class-high}. We will have \(k+1\) bounds, one for each possible first low outcome and one when all outcomes are high. We choose the thresholds to make all bounds equal. Their common value is their geometric mean, in which the thresholds cancel. We prove this assertion first in fixed dimension.

\section{A sharp matrix inequality}\label{sec:matrix}

We use the unnormalized traces and norms of Section~\ref{sec:typical}. In particular \(\|M\|_2^2=\tr(M^\dagger M)\). All operators are extended by identities on missing systems.

\subsection{The bound}

Recall that \(U=\prod_i A_iB_i\), \(V=\prod_i X_iY_i\), and \(E=\prod_i E_iF_i\).
Let \(R\ge 0\) on \(UV\), \(T\ge 0\) on \(UE\). Take contractions on the following systems.
\[
\begin{array}{c@{\qquad}cccc}
 \toprule
 \text{operator} & W_i & G_i & Q_i & P\\
 \text{acts on} & A_iX_iE_i & B_iY_iF_i & X_iY_i & E\\
 \bottomrule
\end{array}
\]
Set \(Q=\prod_i Q_i\) and consider the product
\begin{equation}\label{eq:O}
 \cO=T^{1/2}\Big(\prod_i G_iW_i\Big)P Q R^{1/2}
 \qquad\text{on }UVE.
\end{equation}
The \(G_i,W_i\) all act on separate factors. In general they do not commute with \(P\) or \(Q\). Define
\[
 H_i=\tr_{B_i}(G_i^\dagger G_i)\quad\text{on }Y_iF_i,
\]
and the nonnegative scalars
\begin{align}
 \cL_i&=\tr_{A_i Z_i E}
       \big[W_i^\dagger W_i (PP^\dagger)(Q_iQ_i^\dagger)\big],
       \label{eq:L}\\
 \cH&=\tr_{VE}
       \Big[\Big(\bigotimes_i H_i\Big)(PP^\dagger)(QQ^\dagger)\Big].
       \label{eq:H}
\end{align}
Each is the trace of a product of two positive operators, since \(P\) and the \(Q_i\) have disjoint supports.

\begin{theorem}[Geometric mean bound]\label{thm:matrix}
In the notation above,
\begin{equation}\label{eq:matrix}
 \boxed{\displaystyle
 \hs{\cO}^{2(k+1)}
 \ \le\ \op{T}^{k+1}\,
       \Big(\prod_{j=0}^k\op{R_{J_j}}\Big)\,
          \cH\prod_{i=1}^k\cL_i .}
\end{equation}
The constant \(1\) is optimal.
\end{theorem}

There is one factor for each of the \(k+1\) subsystems \(J_j\). In particular, \(\cL_i\) uses only row \(i\) on the \(UV\) side, while \(\cH\) uses no part of \(U\).

\subsection{Proof by spectral thresholds}

Choose arbitrary numbers \(\lambda_i>0\). Let \(\Pi_i\) be the spectral projection of \(H_i\) for \((\lambda_i,\infty)\) and write \(\Pi_i^-=\one-\Pi_i\). Then
\begin{equation}\label{eq:threshold}
 \Pi_i^- H_i\Pi_i^-\le\lambda_i\one,\qquad
 \Pi_i\le \lambda_i^{-1}H_i .
\end{equation}
Insert \(\one=\Pi_i^-+\Pi_i\) between \(G_i\) and \(W_i\) in \eqref{eq:O}. Group the terms by the first low outcome. Thus in \(\cO_i\) rows before \(i\) use \(\Pi_j\), row \(i\) uses \(\Pi_i^-\), and later rows remain unsplit. In \(\cO_0\) all rows use \(\Pi_j\). This gives \(\cO=\sum_{j=0}^k\cO_j\). For \(k=2\) the three choices are \((-,*),(+,-),(+,+)\), with \(*\) denoting an unsplit row.

\begin{lemma}[First low outcome]\label{lem:low}
For \(1\le i\le k\),
\[
 \hs{\cO_i}^2\le \op{T}\,\op{R_{J_i}}\,\lambda_i\cL_i .
\]
\end{lemma}
\begin{proof}
Bound the leftmost factor \(T^{1/2}\) in operator norm. The other rows of the product in \eqref{eq:O}, including any inserted projections, commute with \(D=G_i\Pi_i^-W_i\). Move those rows to the left and drop them by contractivity. For \(j\ne i\), \(Q_j\) now commutes with every factor to its left and can also be dropped. Thus
\begin{align*}
 \hs{\cO_i}^2
 &\le \op{T}\,\hs{D P Q_i R^{1/2}}^2,\\
 \hs{D P Q_i R^{1/2}}^2
 &=\tr_{J_iE}\big[D P Q_i(R_{J_i}\otimes\one_E)Q_i^\dagger P^\dagger D^\dagger\big]\\
 &\le \op{R_{J_i}}\,
 \tr_{J_iE}\big[D(PP^\dagger)(Q_iQ_i^\dagger)D^\dagger\big].
\end{align*}
We have traced out \((UV)\setminus J_i\) before bounding \(R_{J_i}\). For the remaining trace write
\[
 C=W_i(PP^\dagger)(Q_iQ_i^\dagger)W_i^\dagger\ge 0.
\]
Neither \(C\) nor \(\Pi_i^-\) acts on \(B_i\). Cycling in the full trace and then taking the \(B_i\) trace gives
\[
 \tr_{J_i E}\big[G_i\Pi_i^- C\Pi_i^-G_i^\dagger\big]
 =\tr_{A_i Z_i E}\big[(\Pi_i^- H_i\Pi_i^-) C\big]
 \le\lambda_i\tr_{A_i Z_i E} C=\lambda_i\cL_i .
\]
This uses \(C\ge0\) and the first bound in \eqref{eq:threshold}.
\end{proof}

\begin{lemma}[All outcomes high]\label{lem:high}
One has
\[
 \hs{\cO_0}^2\le \op{T}\,\op{R_V}\,\cH\prod_i\lambda_i^{-1}.
\]
\end{lemma}
\begin{proof}
Each \(\Pi_i\) is disjoint from every \(W_j\), including \(W_i\). Move the projections just to the left of \(P Q\), write \(\Pi=\prod_i\Pi_i\), and bound the factors on the left in operator norm. Then
\begin{align*}
 \hs{\cO_0}^2
 &\le\op{T}\,\hs{\Pi P Q R^{1/2}}^2\\
 &=\op{T}\,\tr_{VE}\big[\Pi P Q(R_V\otimes\one_E)Q^\dagger P^\dagger\Pi\big]\\
 &\le\op{T}\,\op{R_V}\,\tr_{VE}\big[\Pi(PP^\dagger)(QQ^\dagger)\big].
\end{align*}
Here tracing out \(U\) gives \(R_V\), and the last line uses \(\Pi^2=\Pi\). Now
\(\Pi\le (\prod_i\lambda_i^{-1})\bigotimes_i H_i\) on the \(Y_iF_i\) factors, by \eqref{eq:threshold}. Applying this to the positive test \((PP^\dagger)(QQ^\dagger)\) proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
Write \(u_i=\op{R_{J_i}}\cL_i\) for \(i>0\) and \(u_0=\op{R_V}\cH\).
For positive \(u_j\) let \(g=(\prod_{j=0}^k u_j)^{1/(k+1)}\). Taking \(\lambda_i=g/u_i\) makes all \(k+1\) bounds equal to \(\op{T}g\).
The triangle inequality gives
\begin{equation}\label{eq:rough}
 \hs{\cO}^{2}\le (k+1)^2\op{T}\,g .
\end{equation}
When some \(u_j\) vanish, use \(u_j+\varepsilon\) as upper bounds in this argument and pass to the limit.

Apply \eqref{eq:rough} to the \(m\)-fold tensor powers of all input operators, grouping copies of the same register. Each \(H_i\) becomes \(H_i^{\otimes m}\), and \(\hs{\cO}^2,\op{T},u_0,\ldots,u_k\) are all raised to the \(m\)-th power. The factor \((k+1)^2\) stays fixed. Take \(m\)-th roots and let \(m\) tend to infinity. This proves \eqref{eq:matrix}. Taking all input operators, including \(R,T\), to be identities gives equality in any dimensions, with both sides equal to \((\dim UVE)^{k+1}\).
\end{proof}

\section{Transferring eigenvalue bounds between subsystems}\label{sec:smooth}

We now choose the operators in Theorem~\ref{thm:matrix}. We start with \(R\), which must satisfy \(k+1\) bounds on its marginals. Throughout, \(k\) and the two states are fixed. As in Section~\ref{sec:typical}, each register denotes its \(n\) copies, the rates \(\preceq\) refer to \(n\to\infty\), and \(P_J\) denotes the typical projection on the indicated register. Projections on the \(E\) side use \(\sigma\) and those on the \(V\) side use \(\rho\). The common marginal defines \(P_U\) unambiguously.

\subsection{Pair filters}

For disjoint \(G,H\) in either state, define
\[
 K_{G,H}=(P_G\otimes P_H)P_{GH}.
\]
For \(K=K_{G,H}\),
\begin{equation}\label{eq:K}
 \tr KK^\dagger\preceq S(GH),\qquad
 \op{\tr_H KK^\dagger}\preceq S(H\given G),\qquad
 \op{\tr_G KK^\dagger}\preceq S(G\given H).
\end{equation}
The first bound follows from the rank of \(P_{GH}\). Apply \eqref{eq:part} in the two directions for the partial trace bounds.

\subsection{Changing a cut}

\begin{lemma}[Register transfer]\label{lem:transfer}
Let \(s\ge0\), let \(K\) act on \(GH\), and let \(t=KsK^\dagger\). For \(J,G,H\) disjoint,
\begin{align}
 \op{t_{JG}}&\le \op{s_{JGH}}\ \op{\tr_H KK^\dagger},
   \label{eq:remove}\\
 \op{t_{JG}}&\le \op{s_J}\ \op{\tr_G KK^\dagger}.
   \label{eq:add}
\end{align}
\end{lemma}
\begin{proof}
In \eqref{eq:remove}, insert \(s_{JGH}\le\op{s_{JGH}}\one\) and trace out \(H\).
For \eqref{eq:add}, purify \(s\) and write \(D\) for all systems other than \(JGH\) in the purification.
Apply \eqref{eq:remove} on the complementary side, going from \(DGH\) to \(DH\). The two sides of a pure vector have the same nonzero squared Schmidt coefficients, before and after filtering, without normalization. Thus the initial norm is \(\op{s_J}\) and the final norm is \(\op{t_{JG}}\).
\end{proof}

\begin{proposition}[Simultaneous bounds]\label{prop:R}
There exists \(R\ge0\) on \(UV\), of trace at most one, such that
\begin{equation}\label{eq:R}
 \tn{R-\rho_{UV}^{\otimes n}}=o(1),\qquad
 \op{R_{J_j}}\preceq-r_j\quad (0\le j\le k)
\end{equation}
with \(r_j\) as in \eqref{eq:r}.
\end{proposition}
\begin{proof}
Apply \(\prod_{j=0}^kP_{L_j}\) to \(\rho^{\otimes n}\) and call the output \(s\).
The \(L_j\) are disjoint. For each \(j\), the projections off \(L_j\) can only decrease the marginal in the positive semidefinite order. Hence \(\op{s_{L_j}}\preceq-S(L_j)\).
Next apply
\[
 K_*=\prod_{i=1}^k K_{X_i,X_i'}K_{Y_i,Y_i'},\qquad
 R=(K_*sK_*^\dagger)_{UV}.
\]
Trace norm closeness follows by telescoping.

The pair filters in \(K_*\) are disjoint, so we may verify each estimate in the order indicated below, without changing the output.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\quad}c}
 \toprule
 \text{start}&\text{remove by \eqref{eq:remove}}&
 \text{intermediate system}&\text{add by \eqref{eq:add}}&\text{end}\\
 \midrule
 L_i & X_i' & A_iB_iX_i & Y_i & J_i\\
 L_0 & Y_1',\ldots,Y_k' & Y_1\cdots Y_k & X_1,\ldots,X_k & J_0\\
 \bottomrule
\end{array}
\]
In the first row the costs from \eqref{eq:K} are \(S(X_i'\given X_i)\) and \(S(Y_i\given Y_i')\).
All remaining pair filters act on the complement of \(J_i\) and may be applied last.
In the second row the costs are \(S(Y_i'\given Y_i)\) and \(S(X_i\given X_i')\) for each \(i\). These give precisely \(-r_j\) as the upper rates.
\end{proof}

This argument starts from the entropies of disjoint \(L_j\). Drescher and Fawzi \cite{DF} obtain simultaneous smoothing for disjoint or nested subsystems. Collins \cite{Collins} showed that the general assertion fails even for three overlapping pair marginals. Replacing \(r_j\) by \(S(J_j)\) would ask for simultaneous smoothing at the full marginal entropy rates. The explicit difference between the two rates is what allows the construction above.

\section{Comparing the two states}\label{sec:proof}

We apply the matrix inequality to estimates on two scales. The common marginal supplies a lower bound on \(\hs{\cO}^2\) of rate \(-S(U)\). The upper bound includes \(\op{T}\) of rate \(-S(UE)\). The other factors in \eqref{eq:matrix} will supply the entropy \(S(E)\) and the local conditional entropies.

\subsection{Choice of filters and the lower bound}

Use \(R\) from Proposition~\ref{prop:R}. On the \(\sigma\) side take
\[
 T=P_{UE}\sigma_{UE}^{\otimes n}P_{UE},\qquad
 P=\Big[\Big(\bigotimes_{i=1}^k P_{E_i}\Big)\otimes\one_{F_1\cdots F_k}\Big]P_E ,
\]
with tensor factors ordered by their labels. In particular
\begin{equation}\label{eq:T}
 \op{T}\preceq-S(UE),\qquad
 \tr PP^\dagger\preceq S(E),\qquad
 \op{\tr_{E\setminus E_i}PP^\dagger}\preceq S(E)-S(E_i).
\end{equation}
The last estimate follows as in \eqref{eq:K}, removing the projections on the discarded systems.

Use the pair filters of Section~\ref{sec:smooth} to set
\begin{equation}\label{eq:filters}
 W_i=K_{A_i,E_i}^\dagger K_{A_i,X_i},\qquad
 G_i=K_{B_i,F_i}^\dagger K_{B_i,Y_i},\qquad
 Q_i=K_{X_i,Y_i}.
\end{equation}
Each product \(G_iW_i\) has a left part built from \(\sigma\) and a right part built from \(\rho\). More explicitly,
\[
 M=\prod_i K_{A_i,E_i}^\dagger K_{B_i,F_i}^\dagger,\qquad
 N=\prod_i K_{A_i,X_i}K_{B_i,Y_i},\qquad
 \prod_i G_iW_i=MN .
\]
Since \(P\) commutes with \(N\), we have \(\cO=T^{1/2}MPNQR^{1/2}\).

\begin{lemma}[Overlap on \(U\)]\label{lem:lower}
For these operators,
\[
 \liminf_{n\to\infty}n^{-1}\log_2\hs{\cO}^2\ge -S(U).
\]
\end{lemma}
\begin{proof}
Form the two filtered states
\[
 T'=P^\dagger M^\dagger T M P\quad\text{on }UE,\qquad
 R'=N Q R Q^\dagger N^\dagger\quad\text{on }UV .
\]
Cycling the full trace, then tracing over \(E\) and \(V\), gives the exact identity
\begin{equation}\label{eq:overlap}
 \hs{\cO}^2
 =\tr_{UVE}\big[(T'\otimes\one_V)(R'\otimes\one_E)\big]
 =\tr_U(T'_U R'_U).
\end{equation}
Only one factor acts on \(E\) and only one on \(V\).
All projections forming \(T'\) are typical for \(\sigma\), and all those forming \(R'\) are typical for \(\rho\). Thus by telescoping, both marginals in the last trace are \(o(1)\) in trace norm from the same state \(\rho_U^{\otimes n}=\sigma_U^{\otimes n}\).

By Lemma~\ref{lem:mass} there is a projection \(G\) such that
\(T'_U\ge 2^{-n S(U)-o(n)}G\) and \(\tr(G\rho_U^{\otimes n})=1-o(1)\).
Thus \(\tr(GR'_U)=1-o(1)\), giving
\[
 \tr_U(T'_U R'_U)\ge 2^{-n S(U)-o(n)}\tr(GR'_U)
                  \succeq -S(U).
\]
This use of trace norm closeness takes place on the projection, before estimating the exponentially small overlap.
\end{proof}

\subsection{The two local trace estimates}

We keep \(p_i=S(Y_i\given X_i)\) and \(q_i=S(X_i\given Y_i)\) from Section~\ref{sec:classical}.
The key estimates on the two factors in \eqref{eq:filters} are
\begin{equation}\label{eq:local}
 \tr_{A_iX_iE_i} W_i^\dagger W_i \preceq S(E_i)+a_i,\qquad
 \op{\tr_{Y_i}H_i}\preceq b_i .
\end{equation}
Here the first trace is scalar and the second trace leaves an operator on \(F_i\).

To prove the first bound, cycle the full trace and trace out \(E_i,X_i\) to obtain
\[
 \tr_{A_iX_iE_i}W_i^\dagger W_i
 =\tr_{A_i}\big[(\tr_{E_i} K_{A_i,E_i}K_{A_i,E_i}^\dagger)
             (\tr_{X_i} K_{A_i,X_i}K_{A_i,X_i}^\dagger)\big].
\]
Take the first factor in operator norm and the second in trace norm. By \eqref{eq:K} the rate is at most
\[
 S(E_i\given A_i)+S(A_iX_i)=S(E_i)+a_i.
\]
For the second estimate suppress \(i\) and put \(K=K_{B,Y}\), \(J=K_{B,F}\) and \(C_B=\tr_Y KK^\dagger\). Then
\begin{align*}
 \tr_Y H
 &=\tr_{BY}(K^\dagger J J^\dagger K)
   =\tr_B\big[J J^\dagger(C_B\otimes\one_F)\big]\\
 &=\tr_B\big[(C_B^{1/2}\otimes\one_F)J J^\dagger(C_B^{1/2}\otimes\one_F)\big]
 \le\op{C_B}\tr_B J J^\dagger .
\end{align*}
Only factors supported on the traced system were cycled. The last inequality follows by testing on \(F\), and \eqref{eq:K} gives the rate \(S(Y_i\given B_i)+S(B_i\given F_i)=b_i\).

\begin{lemma}\label{lem:rates}
The quantities in \eqref{eq:L} and \eqref{eq:H} satisfy
\begin{align}
 \cL_i&\preceq S(E)+a_i+p_i,\label{eq:ellrate}\\
 \cH&\preceq S(E)+\sum_i(b_i+q_i).\label{eq:highrate}
\end{align}
\end{lemma}
\begin{proof}
In \(\cL_i\), \(W_i\) acts on neither \(E\setminus E_i\) nor \(Y_i\).
Trace these systems out first to get
\[
 \cL_i=\tr_{A_iX_iE_i}\big[
 W_i^\dagger W_i
 (\tr_{E\setminus E_i}PP^\dagger)
 (\tr_{Y_i}Q_iQ_i^\dagger)\big].
\]
The last two factors are on distinct systems. Their norm bounds from \eqref{eq:T} and \eqref{eq:K} contribute \(S(E)-S(E_i)\) and \(p_i\), respectively. The first bound in \eqref{eq:local} gives \eqref{eq:ellrate}.

In \(\cH\), trace out all \(X_i\) first. Each remaining factor \(\tr_{X_i}Q_iQ_i^\dagger\) acts on \(Y_i\), disjoint from \(P\).
Bound these factors by their norms times the identity and then trace out the \(Y_i\). This gives
\[
 \cH\le
 \Big(\prod_i\op{\tr_{X_i}Q_iQ_i^\dagger}\Big)
 \tr_E\Big[(PP^\dagger)\Big(\bigotimes_i\tr_{Y_i}H_i\Big)\Big].
\]
The first product contributes \(\sum_i q_i\). The partial traces of \(H_i\) act on distinct \(F_i\) and contribute \(\sum_i b_i\) by \eqref{eq:local}. Finally \(\tr PP^\dagger\preceq S(E)\).
\end{proof}

\subsection{Conclusion of the comparison}

The correspondence with the classical calculation is now explicit. For thresholds \(\lambda_i=2^{n\theta_i}\), the rate from Lemma~\ref{lem:low} is bounded above by
\(-S(UE)+S(E)-r_i+a_i+p_i+\theta_i\).
For Lemma~\ref{lem:high} it is bounded above by
\(-S(UE)+S(E)-r_0+\sum_i(b_i+q_i-\theta_i)\).
Thus \(\theta_i\) enters exactly where the unavailable conditional entropy \(z_i\) entered in \eqref{eq:class-low} and \eqref{eq:class-high}. Theorem~\ref{thm:matrix} has already eliminated the thresholds.

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Insert Proposition~\ref{prop:R}, \eqref{eq:T} and Lemma~\ref{lem:rates} into Theorem~\ref{thm:matrix}. We obtain
\[
 \hs{\cO}^{2(k+1)}\preceq
 -(k+1)S(UE)-\sum_{j=0}^k r_j
 +(k+1)S(E)+\sum_{i=1}^k(a_i+b_i+p_i+q_i).
\]
By Lemma~\ref{lem:lower} the right side is at least \(-(k+1)S(U)\). Rearranging gives
\[
 \sum_{j=0}^k r_j\le (k+1)I(U:E)+\sum_{i=1}^k(a_i+b_i+D_i).
\]
Now use \(\sum_j r_j=\sum_j S(L_j)-\sum_i d_i\).
\end{proof}

Agreement of the marginals entered only in the lower bound in \eqref{eq:overlap}. In particular the comparison applies when the second state is a relabelled marginal of the first, giving Theorem~\ref{thm:twelve} and hence Theorem~\ref{thm:cone}.

\clearpage
\section{Further questions}\label{sec:outlook}

There are two thresholds. The least number of parties for which the basic inequalities are incomplete lies between \(4\) and \(12\). The first at which the closed quantum entropy cone is nonpolyhedral lies between \(4\) and \(20\). Do they coincide?

Both constructions specify where the extra registers are used. In the twelve-party inequality, separate \(A_i,B_i\) allow the row tests to act on disjoint factors, and the primed registers let us reach three overlapping subsystems from a partition. In the twenty-party family, four groups implement ten conditional entropy estimates, and four additional registers control the cost of normalization on a path of arbitrary length. A more economical way to implement either collection of estimates could lower the corresponding threshold.

The restriction question also remains. Which classical information inequalities occur under identification of registers in balanced quantum inequalities on a larger system? In particular, it would be useful to know whether the number of registers can be bounded in terms of the number of labels alone for a wider class of classical copy constructions.

\end{document}